\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Height Bounds for Surfaces with Ample Cotangent Bundle over Function Fields of Positive Characteristic (Version 2)},
  pdfauthor={Dakota Charles Baker},
  pdfsubject={Version 2, December 22, 2026},
  pdfkeywords={heights, function fields, positive characteristic, ample cotangent bundle, jets, Frobenius}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Kbar}{\overline{K}}
\newcommand{\kbar}{\overline{k}}
\newcommand{\bP}{\mathbb{P}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}

\newcommand{\cH}{\mathcal{H}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\Om}{\Omega}
\newcommand{\dsep}{d_{\mathrm{sep}}}
\newcommand{\dabs}{d_{\mathrm{abs}}}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Diff}{Diff}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Bs}{Bs}

\title[Height bounds for surfaces with ample cotangent bundle]{Height
bounds for surfaces with ample cotangent bundle over function fields of
positive characteristic}

\author{Dakota Charles Baker}
\email{dcb@dakotacharlesbaker.com}
\date{Version 2, December 22, 2026}


\begin{document}

\begin{abstract}
Let $K$ be the function field of a curve over a perfect field of
characteristic $p>0$, and let $X$ be a smooth projective surface over $K$
whose cotangent bundle is ample.  We prove a height bound with an explicit
coefficient for the algebraic points of $X$ in terms of a jet length
$N\in\{1,2,\dots\}\cup\{\infty\}$.  Given a separating element of $K$, $N$
is the nilpotence order of the deformation parameter in the completed local
ring, at a Frobenius morphism, of a scheme of morphisms from $X$ to its
Taylor deformation; equivalently, it is the number of levels of the tower
of finite dominant multisections of the affine jet bundles of $X$.  If $N$
is finite, then for every $\epsilon>0$, outside a proper closed subset, the
canonical height of an algebraic point $P$ satisfies
$h_{K_X}(P)\le(1+\epsilon)\tau^{-1}\cdot 3N\,\dsep(P)+O(1)$ when $K(P)/K$
is separable, where $\dsep(P)$ is the normalized degree of the different
and $\tau$ is a positivity constant of the tautological bundle, and
$h_{K_X}(P)\le(1+\epsilon)\tau^{-1}s^{-1}\dsep(P)+O(1)$ when $K(P)/K$ has
inseparable degree $s>1$; in particular $X(K)$ is not Zariski dense.  For
non-isotrivial $X$ the jet length is finite whenever $K_X^2\le 3c_2(X)$, or
$p+1>\sqrt{K_X^2}$, or the cotangent bundle is slope semistable.  If $N$ is
infinite, $X$ is related to a constant surface by two finite radicial
morphisms whose composite is a power of Frobenius, and $N$ is infinite
exactly when $X_{\Kbar}$ admits a dominant, not necessarily separable,
rational map from a constant variety.  Over a finite constant
field we deduce, in every characteristic, that $X(K)$ is not Zariski dense;
the corresponding constant-domination theorem over algebraically closed
constant fields is due to Gillet and R\"ossler.
Finally, for an arbitrary smooth projective surface over $K$ we prove a
one-grade flag bound: the height of one graded piece of a flag in the
absolute cotangent bundle, the piece selected by an inseparability test at
the point, is at most the normalized degree of the canonical bundle of the
curve of the point, up to a bounded term.
\end{abstract}

\maketitle

\begin{center}
\small Version 2, December 22, 2026
\end{center}

\section{Introduction}
\label{sec:intro}

\subsection{Setting}
\label{subsec:setting}

Let $k$ be a perfect field of characteristic $p>0$, let $B$ be a smooth
projective geometrically integral curve over $k$ of genus $g_B$, and let
$K=k(B)$.  Let $X$ be a smooth projective geometrically integral surface
over $K$ whose cotangent bundle $\Om=\Om^1_{X/K}$ is ample.  We write
\[
  A=K_X=\det\Om,\qquad v=A^2,\qquad c=c_2(X).
\]
In characteristic zero, rational points of varieties with ample cotangent
bundle over function fields were studied by Noguchi \cite{Nog81} and
Martin-Deschamps \cite[Th\'eor\`eme, pp.~39--40]{MD84}, and Moriwaki
\cite[Theorems~A and~B]{Mor95} proved a geometric height inequality for
such varieties when they are not isotrivial.
In positive characteristic, Frobenius twists and purely inseparable maps
enter, and a hypothesis of general type is not enough: over algebraically
closed constant fields of characteristic $p>2$, Gasbarri
\cite[Theorem~4.8 and \S4.6]{Gas16} constructs, from totally inseparable
covers, surfaces of general type over function fields that are not birational
to isotrivial surfaces and whose rational points are Zariski dense.

We measure the failure of Frobenius descent of the jets of $X$ by one
integer, the jet length, and prove a height bound in terms of it.

\subsection{The jet length}
\label{subsec:jetlength}

Fix a separating element $t\in K$.  The Hasse derivatives
$\partial_t^{(j)}$ of $K$ with respect to $t$ are the coefficients of the
Taylor homomorphism
\[
  \theta_K\colon K\longrightarrow K[[T]],\qquad
  a\longmapsto\sum_{j\ge0}\partial_t^{(j)}(a)\,T^j,
\]
the unique ring homomorphism that is the identity on $k$, sends $t$ to
$t+T$ and reduces to the identity modulo $T$.  Let $F_X$ be the absolute
Frobenius of $X$ and let
\[
  b=\max\bigl(\{0\}\cup\{j\ge1:\Hom(F_X^{j*}\Om,\Om)\ne0\}\bigr),
  \qquad q=p^b .
\]
The integer $b$ is finite (Proposition~\ref{prop:bfinite}).  Raising the
coefficients of $\theta_K$ to the $q$-th power gives the ring homomorphism
\[
  \alpha_T\colon K\longrightarrow K[[T]],\qquad
  a\longmapsto\sum_{j\ge0}\bigl(\partial_t^{(j)}a\bigr)^q\,T^j,
  \qquad \alpha_T(t)=t^q+T .
\]
Let $\cH$ be the scheme of morphisms over $R=K[[T]]$ from
$X\otimes_K R$ to $X\otimes_{K,\alpha_T}R$.  Its special fibre contains the
$q$-power relative Frobenius $F^b_{X/K}\colon X\to X^{(q)}$.  We show
(Proposition~\ref{prop:localring}) that the completed local ring of $\cH$ at
this point is
\[
  \widehat{\cO}_{\cH,F^b_{X/K}}\cong
  \begin{cases}K[[T]]/(T^N),&N<\infty,\\ K[[T]],&N=\infty,\end{cases}
\]
for a unique $N=N_{X,t}\in\mathbb{Z}_{\ge1}\cup\{\infty\}$, which we call
the \emph{jet length} of $X$.  It is also the number of levels of a tower
$X=W_0\leftarrow W_1\leftarrow\cdots$ of finite dominant subvarieties of the
affine jet bundles of $X$ (Proposition~\ref{prop:tower}), and it does not
change if $b$ is replaced by a larger integer.

Let $\pi\colon\bP(\Om)\to X$ be the projective bundle of rank-one quotients
of $\Om$, and put
\[
  \tau=\sup\bigl\{\rho>0:\ \cO_{\bP(\Om)}(1)-\rho\,\pi^*A
  \text{ is ample as a $\mathbb{Q}$-divisor}\bigr\}.
\]
Then $0<\tau\le1/2$ (Lemma~\ref{lem:tau}).  For an algebraic point
$P\in X(\Kbar)$ with residue field $L=K(P)$, let $M$ be the maximal
separable subextension of $L/K$, and put
\[
  s(P)=[L:M],\qquad
  \dsep(P)=\frac{\deg\Diff(M/K)}{[M:K]},\qquad
  \dabs(P)=\frac{\deg\omega_{B_L}}{[L:K]}
          =\frac{2g_B-2+\dsep(P)}{s(P)},
\]
where $B_L$ is the smooth projective curve with function field $L$, degrees
are taken over $k$, and the last equality is Lemma~\ref{lem:dabs}.  Heights
$h_A$ are Weil heights normalized by $[L:K]$ (Section~\ref{subsec:heights}).
A variety over an extension field $L$ of $k$ is \emph{constant} if it is the
base change to $L$ of a variety over a finite extension of $k$ contained in
$L$ (or over $\kbar$, when $L\supseteq\kbar$); $X$ is \emph{isotrivial} if
$X_{\Kbar}$ is constant.

\subsection{Results}
\label{subsec:results}

\begin{introthm}[Height versus constant domination]
\label{thm:A}
Let $X$ be a smooth projective geometrically integral surface over $K$ with
ample cotangent bundle, and let $N=N_{X,t}$ be its jet length.  Exactly one
of the following holds.
\begin{enumerate}[label=\textup{(A\arabic*)},leftmargin=*]
\item \emph{Finite jet length.}  $N<\infty$.  Then for every $\epsilon>0$
there is a proper closed subset $Z_\epsilon\subsetneq X$ such that
\begin{equation}\label{eq:mainbound}
  h_A(P)\le\frac{1+\epsilon}{\tau}\cdot
  \begin{cases}
    s(P)^{-1}\,\dsep(P),& s(P)>1,\\[1mm]
    3N\,\dsep(P),& s(P)=1,
  \end{cases}
  \;+\;O_{X,\epsilon}(1)
\end{equation}
for every $P\in X(\Kbar)\setminus Z_\epsilon$.  On the separable branch the
coefficient $3N$ can be replaced by $i$ when the point first leaves the
tower of finite jet multisections at a level $i<N$
(Theorem~\ref{thm:A1bound}).  In this alternative $X(K)$ is not Zariski
dense in $X$, and $X(K')$ is not Zariski dense in $X_{K'}$ for every finite
extension $K'/K$.
\item \emph{Infinite jet length.}  $N=\infty$.  Then there are a smooth
projective surface $Y$ with ample cotangent bundle, defined over a finite
extension of $k$, and finite radicial morphisms over $\Kbar$
\[
  Y_{\Kbar}\xrightarrow{\;f\;}X_{\Kbar}\xrightarrow{\;g\;}Y^{(q^2)}_{\Kbar},
  \qquad g\circ f=F^{2b}_{Y},
\]
where $F^{2b}_Y$ is the relative $q^2$-power Frobenius of $Y$.  Each of $f$
and $g$ has degree $q^2$, and $g^*K_{Y^{(q^2)}}\equiv q\,K_X$ numerically.
The morphisms $f$ and $g$ are defined over a finite separable extension of
$K$ (containing a finite extension of the constants).
\end{enumerate}
Moreover,
\[
  N=\infty\iff X_{\Kbar}\text{ admits a dominant rational map from a
  constant variety},
\]
where the rational map is not required to be separable.
\end{introthm}

In particular, if $b=0$ and $N=\infty$, then $f$ and $g$ are isomorphisms
and $X$ is isotrivial (Remark~\ref{rem:b0}).  The integer $b$ and the
Frobenius levels of the tower are constrained by the Chern numbers of $X$.
For a non-isotrivial $X$, Frobenius descent along $K/K^p$ stops after
finitely many steps (Proposition~\ref{prop:descent}): there are a unique
power $a=p^e$ and a surface $X_0$ with $X\cong X_0^{(a)}$ such that the
extension
\begin{equation}\label{eq:KS}
  0\longrightarrow\cO_{X_0}\,dt\longrightarrow\Om^1_{X_0/k}
   \longrightarrow\Om^1_{X_0/K}\longrightarrow0
\end{equation}
does not split.  We call $X_0$ the \emph{Frobenius-minimal model} of $X$
and~\eqref{eq:KS} its absolute Kodaira--Spencer extension.

\begin{introthm}[Numerical criteria]
\label{thm:B}
Let $X$ be as in Theorem~\ref{thm:A}.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $b>0$, then
\[
  q+1\le\sqrt v,\qquad (q+1)(c+1)\le v .
\]
\item A positive Frobenius level can occur in the tower of finite jet
multisections only if there is a saturated line subbundle
$\cL\subset\Om$, with $\cM=(\Om/\cL)^{\vee\vee}$, such that
\[
  \cM\text{ is ample},\qquad
  \cL\otimes\cM^{-p^j}\text{ is effective}
\]
for some $j\ge1$.  At the first level where the Frobenius exponent of the
tower becomes positive, the line $\cL$ obtained there
\textup{(}Proposition~\textup{\ref{prop:surface}}\textup{)} has an
annihilator in $T_{X/K}$ that is a $p$-closed rational foliation.
\item Suppose $X$ is not isotrivial.  Then alternative~\textup{(A1)} holds
if any of the following conditions is satisfied:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\Om$ is slope semistable with respect to $A$;
\item $p+1>\sqrt v$;
\item $v<(p+1)(c+1)$; in particular $v\le3c$ suffices in every
characteristic;
\item the absolute Kodaira--Spencer extension~\eqref{eq:KS} of the
Frobenius-minimal model remains non-split after every Frobenius pullback
$F_{X_0}^{j*}$, $j\ge0$;
\item on $X_{\Kbar}$, the cotangent bundle is generated at the generic
point by global one-forms, and Frobenius is injective on
$H^1(X_{\Kbar},\cO)$.
\end{enumerate}
\item Under any of the conditions \textup{(1)--(5)}, write $X\cong
X_0^{(a)}$ with $X_0$ the Frobenius-minimal model, where $a=p^e$ is a power
of $p$ \textup{(}$a=1$ if $X$ is itself Frobenius-minimal\textup{)}.  Then
$N_X=a$.
\item In general, for every smooth projective geometrically integral surface
$X_0$ over $K$ with ample cotangent bundle and every power $a$ of $p$,
$N_{X_0^{(a)}}=a\,N_{X_0}$, with $a\cdot\infty=\infty$.
\end{enumerate}
\end{introthm}

In condition~(3) of part~(iii), the inequality $v\le3c$ is a hypothesis on
$X$, and it suffices for every~$p$; it is not automatic, because in
characteristic~$p$ the Bogomolov--Miyaoka--Yau inequality $K^2\le3c_2$ fails
for some surfaces of general type \cite{Eas08}.

\begin{introthm}[Finite constant fields]
\label{thm:C}
If $k$ is finite and $X$ is a smooth projective geometrically integral
surface over $K$ with ample cotangent bundle, then $X(K)$ is not Zariski
dense in $X$.  No non-isotriviality hypothesis and no lower bound on $p$ is
required.
\end{introthm}

The last result needs no positivity.  Let $X$ be any smooth projective
geometrically integral surface over $K$, and let $u,v\in K(X)$ be a
separating transcendence basis of $K(X)/K$.  Then $t,u,v$ is a $p$-basis of
$K(X)$ over $k$, and on a nonempty open subset of $X$ the forms $du$, $dv$,
$dt$ are a frame of the absolute cotangent bundle $\Om^1_{X/k}$.  For a point
$P$ of that open set with residue field $L$ we record the first of $u$, $v$
whose value at $P$ is not a $p$-th power in $L$:
\begin{equation}\label{eq:jP}
  j(P)=\begin{cases}
  1,& u(P)\notin L^p,\\
  2,& u(P)\in L^p,\ v(P)\notin L^p,\\
  3,& u(P),v(P)\in L^p .\end{cases}
\end{equation}

\begin{introthm}[A one-grade flag bound and its additive form]
\label{thm:D}
Let $X$, $u$, $v$ be as above.  There are a projective birational morphism
$\pi\colon\widetilde X\to X$ which is an isomorphism over a nonempty open
subset $U\subseteq X$, and line bundles $\cL_1,\cL_2,\cL_3$ on
$\widetilde X$, the graded pieces of the closure of the flag
$\langle du\rangle\subset\langle du,dv\rangle\subset\Om^1_{X/k}$, with
\[
  \cL_1\otimes\cL_2\otimes\cL_3\cong\pi^*K_X ,
\]
such that the following holds, with $\widetilde P=\pi^{-1}(P)$ for
$P\in U(\Kbar)$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item \emph{One-grade bound.}  For each $j\in\{1,2,3\}$ and every
$P\in U(\Kbar)$ with $j(P)=j$,
\[
  h_{\cL_{j}}(\widetilde P)\le\dabs(P)+O_{X,u,v}(1).
\]
\item \emph{Additive form.}  For every $P\in U(\Kbar)$,
\[
  h_{K_X}(P)\le\dabs(P)+I_{u,v}(P)+O_{X,u,v}(1),
  \qquad
  I_{u,v}(P)=h_{\bigotimes_{j\ne j(P)}\cL_j}(\widetilde P).
\]
\end{enumerate}
In both, $\dabs(P)$ may be replaced by $s(P)^{-1}\dsep(P)$ up to a bounded
term.
\end{introthm}

Since $I_{u,v}(P)=h_{K_X}(P)-h_{\cL_{j(P)}}(\widetilde P)+O(1)$, the
additive form~(b) is equivalent, point by point, to the one-grade bound~(a);
it is not a bound on $h_{K_X}$, and no coefficient on $h_{K_X}$ is
asserted.  Remark~\ref{rem:pencil} computes the defect when $u=s_1/s_0$ is
a ratio of two sections of a line bundle $G$: on the class $j(P)=1$,
$I_{u,v}(P)=h_{K_X}(P)+2h_G(P)-h_{\widetilde Z}(\widetilde P)+O(1)$ for an
effective divisor $\widetilde Z$ on $\widetilde X$, and part~(a) is there a
proximity statement for $\widetilde Z$.  Theorem~\ref{thm:D} is not
used in the proofs of Theorems~\ref{thm:A}--\ref{thm:C}.

\subsection{Relation to earlier work}
\label{subsec:credit}

The constant-domination theorem behind the qualitative non-density statements
is due to Gillet and R\"ossler \cite{GR18}.  Let $K$ be the function field of
a smooth curve over an algebraically closed field $k$, of any
characteristic, and let $X$ be a smooth projective variety over $K$, of any
dimension, with ample cotangent bundle.  By \cite[Theorem~1.2]{GR18}, for
every irreducible component $V$ of the Zariski closure of $X(K)$ there are a
projective variety $V_0'$ over $k$ and a finite surjective morphism from
$V_0'\otimes_kK^{\mathrm{sep}}$ to $V\otimes_KK^{\mathrm{sep}}$.  Applied
over $K\kbar$, this shows for every perfect $k$ that if $X(K)$ is Zariski
dense in $X$, then $X_{\Kbar}$ is dominated by a constant variety.  We claim
no priority for this implication, nor for the domination of $X_{\Kbar}$ by a
constant variety in alternative~(A2).  Over a finite constant field it does
not by itself give non-density, because $X$ may itself be constant; the
additional finite-field step used for Theorem~\ref{thm:C} is
Lemma~\ref{lem:constmaps}, applied to the constant surface that
alternative~(A2) provides.
In the notation of Section~\ref{subsec:jetlength}, the integer~$b$ is the
integer $m_0$ of \cite[\S3, Steps~III and~V]{GR18} in the case where
$X(K)$ is dense (there $m_0$ is the Frobenius exponent after which the tower
of jet schemes of \cite[\S3, Step~III]{GR18} stabilizes), and its finiteness (Proposition~\ref{prop:bfinite}) is a
case of \cite[Proposition~2.3]{GR18}; the degree $p^{2m_0}$ of the
dominating morphism appears in \cite[\S3, Step~IV]{GR18}.  Gillet and
R\"ossler also show \cite[Theorem~1.2]{GR18} that if $X(K)$ is dense and
$p>\dim(X)^2\int_Xc_1(\Om)^{\dim X}$, which for surfaces reads $p>4v$, then
$X_{K^{\mathrm{sep}}}$ is isomorphic to a constant variety.  For surfaces the
same conclusion holds under $p+1>\sqrt v$: if $X(K)$ is dense, then
$N=\infty$, since in alternative~(A1) the set $X(K)$ is not dense, $b=0$ by Theorem~\ref{thm:B}\textup{(i)},
and by Remark~\ref{rem:b0} the morphism $f$ of alternative~(A2) is an
isomorphism, defined over a finite separable extension $K''$ of $K$ that
contains the field of definition of~$Y$, so that $X_{K''}\cong Y\otimes K''$
is constant.  The
hypothesis of alternative~(A2) is $N=\infty$, not the density of $X(K)$,
and its conclusion includes the radicial factorization $g\circ f=F^{2b}_Y$
with $g^*K_{Y^{(q^2)}}\equiv q\,K_X$; Theorem~\ref{thm:A} adds the converse,
that $N=\infty$ whenever $X_{\Kbar}$ admits a dominant rational map from a
constant variety.

In dimension one the corresponding finiteness statements are classical: a
non-isotrivial curve of genus at least two over a function field of
characteristic~$p$ has finitely many rational points (Samuel \cite{Sam66},
extending Grauert's method; see \cite[\S\S1--2]{Vol97}), and the
Mordell--Lang conjecture in characteristic~$p$ was proved by Hrushovski
\cite{Hru96}, after Abramovich and Voloch \cite{AV92} under additional
hypotheses.

R\"ossler \cite[Lemma-Definition~2.1]{Ros14} introduced, for subvarieties
of abelian varieties, the invariant $\mathfrak{DB}(X)=p^{b}$ given by the
formula for~$b$ of Section~\ref{subsec:jetlength}, bounded it by a ratio of
Frobenius-stabilized slopes of~$\Om$, and showed that it equals~$1$ when
$\Om$ is strongly semistable \cite[\S5]{Ros14}.  For surfaces with ample
cotangent bundle, Theorem~\ref{thm:B}\textup{(i)} bounds $q=p^b$ by Chern
numbers, and slope semistability of $\Om$ with respect to $A$ already forces
$b=0$
(Proposition~\ref{prop:surface}\textup{(c)}); this is the step behind
Theorem~\ref{thm:B}\textup{(iii)(1)}.  R\"ossler's conjectural refinement
of the Bombieri--Lang conjecture \cite[Conjecture~1.9]{Ros14} predicts, for a
smooth projective variety $X$ with $\det\Om$ ample over a finitely generated
field of characteristic~$p$, isotriviality when the rational points are dense
and $p>\dim(X)^2\int_Xc_1(\Om)^{\dim X}$.  For ample $\Om$ over a finitely
generated field of transcendence degree one over~$\mathbb{F}_p$ it holds by
\cite[Theorem~1.2]{GR18} \textup{(}see \cite[\S1]{Ros14}\textup{)}; for
surfaces with ample cotangent bundle over such a field (such a field is the
function field of a curve over its finite field of constants),
Theorem~\ref{thm:C}
shows that the rational points are never Zariski dense.

Theorem~\ref{thm:C} does not extend to all surfaces of general type.
Unirational surfaces of general type exist in characteristic~$p$ (Shioda and
Katsura \cite[Theorem~III]{SK79}, for Fermat surfaces), and such surfaces
give counterexamples to Lang-type conjectures over global function fields
(Abramovich and Voloch \cite[\S4, Remark~4.4 and Proposition~4.5]{AV96};
see \cite[\S5(b)]{Vol97}).  Here is an explicit example, with the dominant
map defined over~$\mathbb{F}_p$.  Let
$r\ge4$ be a power of $p$ and let $S\subset\bP^3_{\mathbb{F}_p}$ be the
surface $x^ry-xy^r=z^rw-zw^r$.  It is smooth, and $K_S=\cO_S(r-3)$ is ample,
so $S$ is of general type.  The formulas
\[
  x=\mu^r,\qquad y=\frac{s-s^r}{\mu^{r^2}-\mu},\qquad z=1,\qquad w=s+\mu y
\]
define a dominant rational map $\bP^2\dashrightarrow S$ over $\mathbb{F}_p$,
so the $K$-points of the constant surface $S\otimes_{\mathbb{F}_p}K$ are
Zariski dense for every $K$ as in Section~\ref{subsec:setting}
(Remark~\ref{rem:gentype}).

For curves over function fields of positive characteristic, height
inequalities in terms of the Kodaira--Spencer map are due to Kim
\cite{Kim97} (recalled in \cite[Theorem~2]{KTV00}) and were refined by Kim,
Thakur and Voloch \cite[\S2]{KTV00}.  Jet spaces were used for points over
function fields of characteristic zero by Buium \cite{Bui92}, and some of
his techniques were adapted to positive characteristic by Buium and Voloch
\cite{BV96} (see the introduction of \cite{Ros11}).

To our knowledge, the new contributions of this paper are the height
bound~\eqref{eq:mainbound}, with its explicit coefficient in $N$ and $\tau$,
which is its main result
(alternative~(A1) of Theorem~\ref{thm:A}, with the numerical criteria of
Theorem~\ref{thm:B}), and the one-grade flag bound of
Theorem~\ref{thm:D}.

\subsection{Organization}
\label{subsec:org}

Section~\ref{sec:conv} fixes conventions on fields, heights and projective
bundles.  Section~\ref{sec:affine} studies affine bundles with positive
boundary, the source of the two positivity estimates.  Section~\ref{sec:jets}
constructs the tower of finite jet multisections, bounds its Frobenius
exponents and proves parts (i) and (ii) of Theorem~\ref{thm:B}.
Section~\ref{sec:length} defines the jet length and proves part~(v) of
Theorem~\ref{thm:B}.  Section~\ref{sec:heights} proves the height bound of
alternative~(A1).  Section~\ref{sec:infinite} treats infinite jet length and
proves alternative~(A2).  Section~\ref{sec:domination} proves the
characterization of $N=\infty$ and the rest of Theorem~\ref{thm:B}.
Section~\ref{sec:nondensity} proves the non-density statements of
alternative~(A1) and Theorem~\ref{thm:C}.  Section~\ref{sec:flag} proves
Theorem~\ref{thm:D}.

Version~2 writes out two proofs that Version~1.2 gave in condensed form:
the ampleness of $\det\Om$ (Section~\ref{subsec:bundles}) and the
finiteness step of Lemma~\ref{lem:constmaps}, on which the case $N=\infty$
of Theorem~\ref{thm:C} rests.  It corrects and extends the credit and scope
sentences in the abstract and in Section~\ref{subsec:credit}, on the work of
Gillet and R\"ossler, of R\"ossler and of Gasbarri, adds credit for the case
of curves and for unirational surfaces of general type, and adds the example
of Remark~\ref{rem:gentype}.  It also writes out several standard steps in
Sections~\ref{sec:conv}, \ref{sec:infinite} and~\ref{sec:domination}, and
adds references and locators.  The Northcott property listed as (H4) in
Version~1.2 is not needed and has been removed.  The listed facts (P2)
and~(P3) now carry proofs or references in the text, (P3) for integral
rather than smooth surfaces.  The statements of
Theorems~\ref{thm:A}--\ref{thm:D} and of all lemmas, propositions and
corollaries are as in Version~1.2.

\section{Conventions}
\label{sec:conv}

\subsection{Fields and differents}
\label{subsec:fields}

Throughout, $k$, $B$, $g_B$ and $K=k(B)$ are as in
Section~\ref{subsec:setting}, and $\Kbar$ is an algebraic closure of $K$.
For a finite extension $L$ of $K$ inside $\Kbar$, $B_L$ denotes the normal
closure of $B$ in $L$, a smooth projective curve over $k$ whose constant
field may be a finite extension of $k$.  Degrees of divisors and line
bundles on $B_L$ are taken over $k$; a place $w$ of $L$ is a closed point of
$B_L$, with $\deg w=[\kappa(w):k]$, ramification index $e_w$ over its image
$v$ in $B$, and, when $L/K$ is separable, different exponent $\delta_w$.
Since $k$ is perfect, the residue fields $\kappa(w)$ are perfect, and
$\Om^1_{B_L/k}=\omega_{B_L}$ is the canonical bundle.  For a finite
separable extension $M/K$ the divisor $\Diff(M/K)=\sum_w\delta_w\,w$ on $B_M$
satisfies the Riemann--Hurwitz formula
\begin{equation}\label{eq:RH}
  \omega_{B_M}\cong\pi_M^*\omega_B\bigl(\Diff(M/K)\bigr),\qquad
  \ord_w(\pi_M^*\eta)=e_w\ord_v(\eta)+\delta_w
\end{equation}
for a nonzero rational differential $\eta$ on $B$, where $\pi_M\colon B_M\to
B$ is the projection.  This is \cite[Tags~0C1D and~0C1F]{Stacks}, applied
over the algebraic closure $k_M$ of $k$ in $M$: the projection $\pi_M$
factors as $B_M\to B\times_kk_M\to B$, and the second map is \'etale, $k$
being perfect.  The coefficient at $w$ there is the length of
$\Om^1_{B_M/B}$ at $w$ \cite[Tag~0C1F]{Stacks}, and it is the multiplicity
of $w$ in the divisor of the Dedekind different \cite[Tag~0BW5]{Stacks},
which is the different exponent $\delta_w$ (see also \cite[Ch.~III]{Ser79}).

For $P\in X(\Kbar)$ the quantities $s(P)$, $\dsep(P)$ and $\dabs(P)$ are
defined in Section~\ref{subsec:jetlength}; they depend only on the field
$K(P)$.  For a finite extension $K'/K$ with maximal separable subextension
$M'$ we write $\dsep(K')=\deg\Diff(M'/K)/[M':K]$.

\begin{lemma}\label{lem:dabs}
Let $L/K$ be finite, $M$ its maximal separable subextension and $s=[L:M]$.
Then $L=M^{1/s}$ inside $\Kbar$, and
\[
  \frac{\deg\omega_{B_L}}{[L:K]}=\frac{2g_B-2+\deg\Diff(M/K)/[M:K]}{s}.
\]
If $L\subseteq K'$ for a finite extension $K'/K$, then
$\deg\Diff(M/K)/[M:K]\le\dsep(K')$ and $s\le[K':K]$.
\end{lemma}

\begin{proof}
The field $M$ is finitely generated of transcendence degree one over the
perfect field $k$, so $[M:M^p]=p$ and $M^{1/p}$ is the only purely
inseparable extension of $M$ of degree $p$ in $\Kbar$; by induction $L$,
being purely inseparable of degree $s$ over $M$, equals $M^{1/s}$.  The map
$x\mapsto x^s$ is an isomorphism of fields $L\to M$ which restricts to the
automorphism $c\mapsto c^s$ of $k$; it induces an isomorphism of schemes
$B_M\to B_L$ carrying $\omega_{B_M}$ to $\omega_{B_L}$, and since it is
semilinear over an automorphism of $k$ it preserves degrees over $k$.  Hence
$\deg\omega_{B_L}=\deg\omega_{B_M}=[M:K](2g_B-2)+\deg\Diff(M/K)$
by~\eqref{eq:RH}, and $[L:K]=s[M:K]$.  For the last assertion, $M\subseteq
M'$, the different is multiplicative in the tower $M'/M/K$, so
$\deg\Diff(M'/K)=\deg\Diff(M'/M)+[M':M]\deg\Diff(M/K)\ge[M':M]\deg\Diff(M/K)$;
divide by $[M':K]$.  Finally $s\le[L:K]\le[K':K]$.
\end{proof}

In particular $\dsep(P)\ge0$, $\dsep(P)=0$ and $s(P)=1$ for $P\in X(K)$, and
$\dabs(P)=(2g_B-2+\dsep(P))/s(P)$, as stated in
Section~\ref{subsec:jetlength}.

\subsection{Heights}
\label{subsec:heights}

Let $V$ be a projective variety over $K$ and $\cM$ a line bundle on $V$.
Choose a projective flat model $\mathcal V\to B$ of $V$ and an extension
$\widetilde{\cM}$ of $\cM$ to a line bundle on $\mathcal V$.  For
$P\in V(\Kbar)$ and a finite extension $L\supseteq K(P)$, the point $P$
extends uniquely to a morphism $\widetilde P_L\colon B_L\to\mathcal V$ over
$B$, and
\[
  h_{\cM}(P)=\frac{\deg\widetilde P_L^{\,*}\widetilde{\cM}}{[L:K]}
\]
does not depend on $L$.  We use the following standard properties (see
also \cite[Ch.~3--4]{Lan83}, \cite[Ch.~2]{BG06}), proved below;
all of them hold up to functions bounded on $V(\Kbar)$, and
``$O(1)$'' always denotes such a function, depending on the fixed geometric
data but not on the point.
\begin{enumerate}[label=\textup{(H\arabic*)},leftmargin=*]
\item $h_{\cM}$ is independent of the model and the extension up to $O(1)$.
\item $h_{\cM\otimes\cM'}=h_{\cM}+h_{\cM'}+O(1)$, and
$h_{\phi^*\cM}=h_{\cM}\circ\phi+O(1)$ for a morphism $\phi\colon V'\to V$ of
projective $K$-varieties.
\item If $\sigma_0,\dots,\sigma_n\in H^0(V,\cM)$ have common zero locus $Z$,
then $h_{\cM}(P)\ge-O(1)$ for $P\notin Z$.  In particular
$h_{\cM}\ge-O(1)$ on $V(\Kbar)$ if $\cM$ is globally generated, and
$h_{\cM}\ge-O(1)$ off the support of $D$ if $\cM=\cO(D)$ with $D$ effective.
\end{enumerate}

\begin{proof}[Proof of \textup{(H1)--(H3)}]
Let $f\colon\mathcal V\to B$ be a projective flat model, $\cN$ a line bundle
on $\mathcal V$ and $\sigma\in H^0(V,\cN|_V)$.  Clearing denominators on a
finite affine cover gives an effective divisor $\Delta$ on $B$ with
$\sigma\in H^0(\mathcal V,\cN\otimes f^*\cO_B(\Delta))$.  Hence, if
$\sigma(P)\ne0$, then $\deg\widetilde P_L^{\,*}\cN\ge-[L:K]\deg\Delta$.
(H1) Two models are both dominated by the closure of the diagonal copy of $V$
in their fibre product over $B$, and on it the two extensions of $\cM$ differ
by a line bundle $\cN$ which is trivial on $V$; apply the remark to the
trivializing section and to its inverse.
(H2) Additivity is clear on one model.  For $\phi\colon V'\to V$, take as
model of $V'$ the closure of the graph of $\phi$ in the fibre product of a
model of $V'$ with $\mathcal V$; then $\phi$ extends and the two degrees
agree.
(H3) Choose one $\Delta$ for all the $\sigma_i$.  If $P\notin Z$, then
$\sigma_i(P)\ne0$ for some $i$.
\end{proof}

We also use the following way of computing a height from sections.

\begin{lemma}\label{lem:localheight}
Let $\sigma_0,\dots,\sigma_n$ generate $\cM$ and let $P\in V(L)$.  Let $\cN$
be a line bundle on $B_L$ together with an isomorphism of its generic fibre
with the $L$-line $P^*\cM$.  For each place $w$ of $L$ choose a generator
$\zeta_w$ of $\cN$ at $w$ and put
$\varepsilon_w(P)=\max_m\bigl(-\ord_w(\sigma_m(P)/\zeta_w)\bigr)$.  Then
$\varepsilon_w(P)=0$ for all but finitely many $w$, and
\[
  h_{\cM}(P)=\frac{1}{[L:K]}\Bigl(\deg\cN+\sum_w\varepsilon_w(P)\deg w\Bigr)
  +O(1),
\]
where the bounded term depends neither on $P$, $L$ nor on $\cN$.
\end{lemma}

\begin{proof}
The values $\sigma_m(P)$ are rational sections of $\cN$, not all zero, and by
the definition of $\varepsilon_w(P)$ they are regular sections of
$\cN(\sum_w\varepsilon_w(P)w)$ generating it at every place.  Let
$\phi\colon V\to\bP^n$ be the morphism given by the $\sigma_m$, so that
$\cM=\phi^*\cO(1)$.  The extension of $\phi(P)$ to $B_L\to\bP^n_B$ is given
by these sections and pulls $\cO(1)$ back to the line bundle they generate,
$\cN(\sum_w\varepsilon_w(P)w)$.  Now apply (H1) and (H2) to $\phi$ and the
standard model of $\bP^n$ over $B$.
\end{proof}

\subsection{Projective bundles and positivity}
\label{subsec:bundles}

For a vector bundle $E$ on a scheme $W$, $\bP(E)$ is the projective bundle of
rank-one quotients of $E$, with tautological quotient $\pi^*E\to\cO(1)$ and
$\pi_*\cO(1)=E$; a point of $\bP(E)$ over $w$ is a nonzero linear form on the
fibre $E^\vee_w$ up to scaling, equivalently a one-dimensional quotient of
$E_w$.  A vector bundle on a projective variety is \emph{ample} if
$\cO_{\bP(E)}(1)$ is ample.  We use the following facts, valid over any
field:
\begin{enumerate}[label=\textup{(P\arabic*)},leftmargin=*]
\item If $E$ is ample and $\phi\colon W'\to W$ is finite, then $\phi^*E$ is
ample, since $\bP(\phi^*E)\to\bP(E)$ is finite and pulls $\cO(1)$ back to
$\cO(1)$.  In particular every Frobenius pullback $F_W^{j*}E$ of an ample $E$
is ample.
\item Let $E$ be ample on an integral projective variety $W$ of positive
dimension, $C\subseteq W$ an integral curve, $\nu\colon\widetilde C\to W$ the
map from its normalization, and $\nu^*E\to Q$ a surjection onto a line
bundle.  Then $\deg Q>0$: the surjection is a section
$\sigma\colon\widetilde C\to\bP(\nu^*E)$ with $\sigma^*\cO(1)=Q$, a closed
immersion, and $\cO(1)$ is ample by \textup{(P1)}.  Consequently
$H^0(W,E^\vee)=0$: a nonzero section gives a nonzero map $E\to\cO_W$, and on a
curve through a point where it is nonzero its image is a quotient line bundle
of $\nu^*E$ of nonpositive degree.
\item For $E$ of rank two on an integral projective surface $W$, with
$\xi=c_1(\cO_{\bP(E)}(1))$, one has $\xi^2-\pi^*c_1(E)\,\xi+\pi^*c_2(E)=0$ as
operations on cycles \cite[Tags~02U0 and~02U1]{Stacks}, hence
$\xi^3=c_1(E)^2-c_2(E)$, $\xi^2\cdot\pi^*D=c_1(E)\cdot D$ for a divisor class
$D$, and $\xi\cdot\pi^*[\mathrm{pt}]=1$ for a rational point
$\mathrm{pt}$ (in general $\deg\mathrm{pt}$).
\end{enumerate}

From now until Section~\ref{sec:flag}, $X$ is a smooth projective
geometrically integral surface over $K$ with $\Om=\Om^1_{X/K}$ ample, and
$A$, $v$, $c$ are as in Section~\ref{subsec:setting}.  The line bundle
$A=\det\Om$ is ample.  Indeed, fix a very ample line bundle $H_0$ on $X$ and
embed $X$ in $\bP^n_K$ by it.  Since $\pi_*\cO_{\bP(\Om)}(m)=\mathrm{Sym}^m\Om$
and $R^j\pi_*\cO_{\bP(\Om)}(m)=0$ for $m\ge0$ and $j>0$, Serre vanishing for
the ample $\cO_{\bP(\Om)}(1)$ gives, for $m$ large and every $i\ge1$,
\[
  H^i(X,\mathrm{Sym}^m\Om\otimes H_0^{-1-i})
  =H^i\bigl(\bP(\Om),\cO(m)\otimes\pi^*H_0^{-1-i}\bigr)=0
\]
(only $i=1,2$ matter, as $\dim X=2$).  So $\mathrm{Sym}^m\Om\otimes H_0^{-1}$
is $0$-regular on $\bP^n$ in the sense of Castelnuovo and Mumford, hence
globally generated \cite[Tag~08A8]{Stacks}.  Its determinant
$A^{m(m+1)/2}\otimes H_0^{-(m+1)}$ is then globally generated, and
$A^{m(m+1)/2}$, the product of a globally generated and an ample line
bundle, is ample.
Moreover $H^0(X,T_X)=0$ by (P2), where $T_X=\Om^\vee$.

\begin{lemma}\label{lem:tau}
$0<\tau\le1/2$.  For every rational $0<\rho<\tau$ there are integers
$\ell,m>0$ with $\rho=\ell/m$ such that
\begin{equation}\label{eq:gg}
  \cO_{\bP(\Om)}(m)\otimes\pi^*A^{-\ell}
\end{equation}
is globally generated.
\end{lemma}

\begin{proof}
Since $\cO_{\bP(\Om)}(1)$ is ample and ampleness is open in the
N\'eron--Severi space, $\cO(1)-\rho\pi^*A$ is ample for small $\rho>0$, so
$\tau>0$.  If $\cO(1)-\rho_0\pi^*A$ is ample and $\rho<\rho_0$, then
$\cO(1)-\rho\pi^*A$ is the sum of an ample class and the nef class
$(\rho_0-\rho)\pi^*A$, hence ample; so for rational $\rho<\tau$ some multiple
$m(\cO(1)-\rho\pi^*A)$ with $m\rho\in\mathbb{Z}$ is very ample.  For the
bound, put $\xi=c_1(\cO_{\bP(\Om)}(1))$ and $H=\pi^*A$.  By (P3),
$(\xi-\rho H)^2\cdot H=\xi^2H-2\rho\,\xi H^2+\rho^2H^3=(1-2\rho)\,v$.  If
$\xi-\rho H$ is ample, the left side is positive, since $H$ is the pullback
of an ample class from the surface $X$; as $v>0$, this gives $\rho<1/2$.
\end{proof}

\subsection{Frobenius and Taylor homomorphisms}
\label{subsec:frob}

For a scheme $Z$ of characteristic $p$, $F_Z$ is its absolute Frobenius.
For a $K$-scheme $Z$ and $a=p^e$, $Z^{(a)}=Z\times_{K,F_K^e}K$ is its
Frobenius twist and $F^e_{Z/K}\colon Z\to Z^{(a)}$ its relative Frobenius;
then $F_Z^e$ is the composite of $F^e_{Z/K}$ with the projection
$Z^{(a)}\to Z$, and
$(F^e_{Z/K})^*\Om^1_{Z^{(a)}/K}=F_Z^{e*}\Om^1_{Z/K}$.  For $X$ smooth
projective of dimension two, $F^e_{X/K}$ is finite and flat of degree $a^2$.
Indeed, $X$ is locally \'etale over $\mathbb A^2_K$, relative Frobenius
commutes with \'etale base change \cite[Tag~0EBS]{Stacks}, and on
$\mathbb A^2_K$ it is free with basis the monomials of degree $<a$ in each
variable.

The integer $b$ and $q=p^b$ are as in Section~\ref{subsec:jetlength}.  The
separating element $t\in K$ is fixed.  For every separable algebraic
extension $L$ of $K$, the Taylor homomorphism $\theta_K$ extends uniquely to
a ring homomorphism $\theta_L\colon L\to L[[T]]$ reducing to the identity
modulo $T$: write $L=k(t)(x)$ with $x$ a root of a separable polynomial $G$;
the image of $x$ must be a root of $G^{\theta}$ in $L[[T]]$ lifting $x$, and
there is exactly one by Hensel's lemma.  The same argument shows that
$\theta_L$ is the identity on the algebraic closure of $k$ in $L$.  We write
$\partial_t^{(j)}$ also for the coefficients of $\theta_L$.

Since $k$ is perfect and $K$ has transcendence degree one over $k$, we have
$[K:K^p]=p$, and $K=K^p(t)$ because $K/k(t)$ is separable.  So $t$ is a
$p$-basis of $K$ over $k$ and $\Om^1_{K/k}=K\,dt$
\cite[Tag~07P2]{Stacks}, and
\begin{equation}\label{eq:abs}
  0\longrightarrow\cO_X\,dt\longrightarrow\Om^1_{X/k}\longrightarrow
  \Om\longrightarrow0
\end{equation}
is an exact sequence of vector bundles on $X$ \cite[Tag~02K4]{Stacks}.  For a
field $F$ finitely generated over $k$, the kernel of $d\colon F\to\Om^1_{F/k}$
is $F^p$: a separating transcendence basis $x_1,\dots,x_n$ is a $p$-basis, so
the $dx_i$ are a basis of $\Om^1_{F/k}$ \cite[Tag~07P2]{Stacks}, and for
$f=\sum_{0\le e_i<p}c_e^px^e$ the coefficient of $dx_i$ in $df$ is
$\sum_ee_ic_e^px^ex_i^{-1}$, which vanishes only if $c_e=0$ whenever
$e_i\ne0$, since the monomials $x^ex_i^{-1}$ with $e_i\ne0$ are distinct
members of the $F^p$-basis $\{x^{e'}:0\le e'_j<p\}$ of $F$; so $df=0$
forces $f=c_0^p$.

\section{Affine bundles with positive boundary}
\label{sec:affine}

Throughout this section $W$ is an integral projective variety over $K$
with a finite surjective morphism $v_W\colon W\to X$, and
\begin{equation}\label{eq:ext}
  0\longrightarrow\cO_W\xrightarrow{\;1\;}E\longrightarrow v_W^*\Om
  \longrightarrow0
\end{equation}
is an extension of vector bundles on $W$.  Put $\cP=\bP(E)$, with projection
$\pi\colon\cP\to W$, and let $D=\bP(v_W^*\Om)\subset\cP$ be the closed
subscheme of quotients of $E$ that factor through $E\to v_W^*\Om$.  The
distinguished section $1\in H^0(W,E)=H^0(\cP,\cO_\cP(1))$ vanishes exactly
on $D$: a one-dimensional quotient $\lambda$ of $E_w$ kills $1$ if and only if
it factors through $(v_W^*\Om)_w$.  Hence
\[
  \cO_\cP(D)\cong\cO_\cP(1),\qquad
  \cO_\cP(D)|_D\cong\cO_{\bP(v_W^*\Om)}(1),
\]
and $\cO_\cP(D)|_D$ is ample by (P1).  The open set $\cP\setminus D$ is the
affine bundle of linear forms $\lambda$ on the fibres of $E$ normalized by
$\lambda(1)=1$; two such forms over the same point differ by a linear form on
$v_W^*\Om$, so $\cP\setminus D\to W$ is a torsor under $v_W^*T_X$, and it is
affine over $W$.  Put $H=\pi^*v_W^*A$.  We fix $\rho=\ell/m_0$ as in
Lemma~\ref{lem:tau}, so that~\eqref{eq:gg} with $m=m_0$ is globally
generated; its pullback to $D=\bP(v_W^*\Om)$ shows that
\begin{equation}\label{eq:nefD}
  m_0\,D|_D-\ell\,H|_D\ \text{ is globally generated, so }\
  D|_D-\rho H|_D\ \text{ is nef.}
\end{equation}

\begin{lemma}[compactification]
\label{lem:compact}
For all sufficiently large $m$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item $\cO_\cP(mD)$ is globally generated;
\item the base locus $\Bs(mD-H)$ of $\cO_\cP(mD)\otimes\cO(-H)$ is disjoint
from $D$;
\item $\Bs(mD-H)$ is finite over $W$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $G\in\{0,H\}$ and consider the exact sequences
\[
  0\to\cO_\cP((m-1)D-G)\to\cO_\cP(mD-G)\to\cO_D(mD-G)\to0 .
\]
Since $D|_D$ is ample, for $m\ge m_1$ the sheaf $\cO_D(mD-G)$ is globally
generated and has vanishing $H^1$.  Then
$H^1(\cP,(m-1)D-G)\to H^1(\cP,mD-G)$ is surjective for $m\ge m_1$, so the
finite dimensions $h^1(\cP,mD-G)$ are non-increasing and eventually
constant; from then on these maps are isomorphisms, the connecting maps
$H^0(\cO_D(mD-G))\to H^1(\cP,(m-1)D-G)$ vanish, and restriction
$H^0(\cP,mD-G)\to H^0(D,\cO_D(mD-G))$ is surjective.  As $\cO_D(mD-G)$ is
globally generated, the base locus of $mD-G$ does not meet $D$.  This is
(b) for $G=H$; for $G=0$, the section $1^{\otimes m}$ of $\cO(mD)$ does not
vanish off $D$, which gives (a).  For (c), $\Bs(mD-H)$ is closed in $\cP$,
hence proper over $W$, and contained in $\cP\setminus D$, hence affine over
$W$; a proper affine morphism is finite.
\end{proof}

\begin{lemma}[uniqueness]
\label{lem:unique}
The torsor $\cP\setminus D$ contains at most one reduced integral closed
subvariety $W'$ that is finite and dominant over $W$.  If $W'$ exists, the
extension of function fields $K(W')/K(W)$ is purely inseparable, and
$W'\subseteq\Bs(mD-H)$ for every $m\ge1$.
\end{lemma}

\begin{proof}
First, a nonzero section of $u^*T_X$ cannot exist on an integral projective
variety $W''$ with a finite surjective map $u\colon W''\to X$: by (P1) and
(P2), $u^*\Om$ is ample and $H^0(W'',(u^*\Om)^\vee)=0$.

Let $W',W''$ be two such subvarieties.  A component of the normalization of
$W'\times_WW''$ dominating $W$ is an integral projective variety $W'''$,
finite over $W$, with maps to $W'$ and $W''$ over $W$; they define two
sections of the pullback of the torsor to $W'''$, whose difference is a
section of the pullback of $T_X$, hence zero.  So $W'$ and $W''$ have the
same image of the generic point of $W'''$, and $W'=W''$.  If the separable
degree of $K(W')/K(W)$ were larger than one, a finite normal extension of
$K(W)$ containing $K(W')$, with normalization $W'''$, would carry two
distinct $K(W)$-embeddings of $K(W')$, hence two distinct morphisms
$W'''\to W'\subseteq\cP\setminus D$ over $W$; this is excluded by the same
argument.  Finally, on $W'$ the section $1$ trivializes $\cO(D)$, so
$\cO(mD-H)|_{W'}\cong(v_W\circ\pi)^*A^{-1}|_{W'}$, the inverse of a line
bundle that is ample by (P1); it has no nonzero sections on the positive
dimensional projective variety $W'$, so every section of $mD-H$ vanishes on
$W'$.
\end{proof}

When $W'$ exists we call it the \emph{finite multisection} of the torsor.
The following numerical criterion for bigness is Siu's inequality
(compare \cite[\S2.2]{Laz04}, where it is stated over $\mathbb C$).  We
give a proof for semiample bundles, valid over any infinite field, which
suffices since $K$ is infinite.

\begin{lemma}[Siu's inequality]
\label{lem:siu}
Let $V$ be an integral projective variety of dimension $d\ge1$ over an
infinite field, let $\cD,\cG$ be line bundles on $V$ some positive multiples
of which are globally generated, and let $\theta>0$ be rational with
$\cD^d>d\theta\,\cD^{d-1}\cdot\cG$.  Then $H^0(V,m(\cD-\theta\cG))\ne0$ for
some $m>0$ with $m\theta\in\mathbb{Z}$.
\end{lemma}

\begin{proof}
The hypothesis is homogeneous under $(\cD,\cG)\mapsto(r\cD,r\cG)$, so we may
assume $\cD$ and $\cG$ globally generated.  For a projective scheme $Z$ of
dimension $e$ and a globally generated line bundle $\cD$ on $Z$, given by a
morphism $\phi\colon Z\to\bP^M$, the Leray spectral sequence and Serre
vanishing give $h^i(Z,m\cD)=h^0(\phi(Z),R^i\phi_*\cO_Z\otimes\cO(m))=
O(m^{e-i})$ for $i\ge1$, because $R^i\phi_*\cO_Z$ is supported where the
fibres have dimension at least $i$; with the Snapper polynomial
\cite[Ch.~I]{Kle66}, \cite[Tags~0BEM, 0BEN, 0BEP and~0BEW]{Stacks} this gives
$h^0(Z,m\cD)=(\cD^e\cdot[Z])\,m^e/e!+O(m^{e-1})$.  Choose a nonzero
$\sigma\in H^0(V,\cG)$, let $E=\operatorname{div}\sigma$, an effective
Cartier divisor on $V$, and choose $\sigma'\in H^0(V,\cG)$ not vanishing at
any associated point of $E$ (possible since the field is infinite and $\cG$
is globally generated).  For $m$ with $j=m\theta\in\mathbb{Z}$, the exact
sequences
$0\to\cO_V(m\cD-(i+1)\cG)\xrightarrow{\sigma}\cO_V(m\cD-i\cG)\to
\cO_E(m\cD-i\cG)\to0$ and the injections
$\cO_E(m\cD-i\cG)\xrightarrow{\sigma'^i}\cO_E(m\cD)$ give
\[
  h^0(V,m\cD-j\cG)\ge h^0(V,m\cD)-j\,h^0(E,m\cD)
  =\frac{m^d}{d!}\bigl(\cD^d-d\theta\,\cD^{d-1}\cdot\cG\bigr)+O(m^{d-1}),
\]
using $\cD^{d-1}\cdot[E]=\cD^{d-1}\cdot\cG$.  This is positive for large
$m$.
\end{proof}

\begin{lemma}[the terminal estimate]
\label{lem:terminal}
Suppose that $\cP\setminus D$ contains no reduced integral closed subvariety
finite and dominant over $W$.  For every rational $0<\theta<\rho/3$ there is
a proper closed subset $Z\subsetneq X$ such that
\[
  h_D(y)\ge\theta\,h_A(x)-O(1)
\]
for every $y\in(\cP\setminus D)(\Kbar)$ whose image $x$ in $X$ is not in
$Z$.
\end{lemma}

\begin{proof}
Let $V\subseteq\cP$ be an integral closed subvariety, not contained in $D$,
whose image in $X$ is dense, and let $d=\dim V$, so $2\le d\le4$.  We claim
\begin{equation}\label{eq:numV}
  D^d\cdot V>d\theta\,D^{d-1}H\cdot V .
\end{equation}
First, $V\cap D\ne\emptyset$: otherwise $V$ is closed in $\cP$ and contained
in $\cP\setminus D$, hence proper and affine, so finite, over $W$; its image
in $W$ is closed of dimension $d\ge2=\dim W$, so $V$ would be finite and
dominant over $W$, contrary to the hypothesis.  Let $Z_V=D\cdot V$, an
effective cycle of dimension $d-1$ on $D$, nonzero by what was just shown.
Since $D|_D$ is ample, $D^d\cdot V=(D|_D)^{d-1}\cdot Z_V>0$.  By~\eqref{eq:nefD},
\[
  D^d\cdot V-\rho\,D^{d-1}H\cdot V=(D|_D)^{d-2}\,(D|_D-\rho H|_D)\cdot Z_V\ge0 .
\]
If $d\in\{2,3\}$, then $d\theta<\rho$; if $D^{d-1}H\cdot V>0$ this gives
\eqref{eq:numV}, and otherwise \eqref{eq:numV} reads $D^d\cdot V>0$.  If
$d=4$, then $V=\cP$, and on $D=\bP(v_W^*\Om)$, by (P3) applied to the rank-two
bundle $v_W^*\Om$ on the surface $W$ (whose Chern classes are $v_W^*$ of
those of $\Om$),
\[
  D^3H=(D|_D)^2\cdot H|_D=\deg(v_W)\,v,\qquad
  D^2H^2=\deg(v_W)\,v,\qquad DH^3=0 .
\]
Hence $0\le(D|_D-\rho H|_D)^3=D^4-3\rho D^3H+3\rho^2D^2H^2$, that is
$D^4\ge3\rho(1-\rho)D^3H\ge\tfrac32\rho\,D^3H$ by Lemma~\ref{lem:tau}, and
$\tfrac32\rho>4\theta$ because $\theta<\rho/3$.  This proves~\eqref{eq:numV}.

The bundles $D$ (Lemma~\ref{lem:compact}(a)) and $H$ are semiample, so by
Lemma~\ref{lem:siu} there are $m>0$ with $m\theta\in\mathbb{Z}$ and a nonzero
section $\sigma_V$ of $\cO_V(mD-m\theta H)$.  By (H3) and (H2),
$m\,h_D(y)\ge m\theta\,h_H(y)-O(1)=m\theta\,h_A(x)-O(1)$ for $y\in V$ outside
the zero divisor of $\sigma_V$.

Start with $V=\cP$.  The irreducible components of the zero divisor of
$\sigma_V$ are of three kinds: those contained in $D$, those whose image in
$X$ is not dense, and the others, to which we apply the same construction.
Dimensions drop at each step, so the process stops; let $Z$ be the union of
the closures of the images in $X$ of all components of the second kind met
along the way, a proper closed subset of $X$.  If $y\in\cP\setminus D$ lies
over $x\notin Z$, then at each step either $y$ is off the zero divisor, and
the estimate holds, or $y$ lies on a component of the third kind, of smaller
dimension.  Only finitely many sections and constants occur.
\end{proof}

\begin{lemma}[the non-terminal estimate]
\label{lem:nonterminal}
Suppose $\cP\setminus D$ contains the finite multisection $W'$.  Then
\[
  h_D(y)\ge\rho\,h_A(x)-O(1)
\]
for every $y\in(\cP\setminus D)(\Kbar)\setminus W'$, where $x$ is the image
of $y$ in $X$.
\end{lemma}

\begin{proof}
Let $\nu\colon\widetilde W\to W'$ be the normalization and $u\colon
\widetilde W\to W$ the composite, which is finite and surjective.  The point
of $W'$ over each point of $W$ gives a normalized linear form on $u^*E$,
that is, a splitting $u^*E=\cO\oplus F$ with $F\cong u^*v_W^*\Om$ the kernel
of that form.  Let $\cP'=\cP\times_W\widetilde W=\bP(\cO\oplus F)$, with its
finite map $\cP'\to\cP$.  By the global generation of~\eqref{eq:gg}, the
sections of $\mathrm{Sym}^{m_0}F\otimes u^*v_W^*A^{-\ell}$ pulled back from
$H^0(X,\mathrm{Sym}^{m_0}\Om\otimes A^{-\ell})$ generate it, and through
$\mathrm{Sym}^{m_0}F\subseteq\mathrm{Sym}^{m_0}(\cO\oplus F)$ they are
sections of $\cO_{\cP'}(m_0)\otimes\cO(-\ell H)$.  At a point of $\cP'$ given
by a one-dimensional quotient $\lambda$ of $\cO\oplus F$ they all vanish if
and only if $\lambda^{\otimes m_0}$ kills $\mathrm{Sym}^{m_0}F$, that is, if
and only if $\lambda|_F=0$; these points form the section of $\cP'$
corresponding to $\cO$, whose image in $\cP$ is $W'$.  A point
$y\in\cP\setminus W'$ lifts to a point $y'$ of $\cP'$ off that section, and
(H3), (H2) give $m_0\,h_D(y)-\ell\,h_A(x)=h_{m_0D-\ell H}(y')+O(1)\ge-O(1)$.
\end{proof}

The factor three separating Lemma~\ref{lem:terminal} from
Lemma~\ref{lem:nonterminal} is the source of the coefficient $3N$ in
Theorem~\ref{thm:A}.

\section{Jets and the tower of finite multisections}
\label{sec:jets}

\subsection{Jet schemes}
\label{subsec:jetschemes}

For $i\ge0$ let $\theta_i\colon K\to K[T]/(T^{i+1})$ be the Taylor
homomorphism modulo $T^{i+1}$.  The \emph{$i$-th jet scheme} $J_iX$
represents the functor on $K$-algebras
\begin{equation}\label{eq:jet}
  J_iX(R)=\Hom_K\bigl(\Spec R[T]/(T^{i+1}),\,X\bigr),
\end{equation}
where $R[T]/(T^{i+1})$ is a $K$-algebra through $\theta_i$ (applied
coefficientwise).  It exists and is quasi-projective: it is the Weil
restriction, along the finite free extension $K\subset K[T]/(T^{i+1})$, of
the base change of $X$ along $\theta_i$ \cite[\S7.6]{BLR90}.
Reduction modulo $T^i$ gives morphisms $J_iX\to J_{i-1}X$, and $J_0X=X$.

\begin{lemma}\label{lem:torsor}
The morphism $J_iX\to J_{i-1}X$ is a torsor under the pullback of $T_X$,
locally trivial in the Zariski topology.  For an integral closed subvariety
$W\subseteq J_{i-1}X$ that is finite and surjective over $X$, the restriction
$\cT=J_iX\times_{J_{i-1}X}W$ is identified with $\bP(E)\setminus D$ for an
extension $E$ as in~\eqref{eq:ext}, namely the bundle of functions on $\cT$
that are affine-linear along the fibres.
\end{lemma}

\begin{proof}
Let $R$ be a $K$-algebra and $\bar x\in J_{i-1}X(R)$, with reduction
$x_0\in X(R)$.  The kernel of $R[T]/(T^{i+1})\to R[T]/(T^i)$ is
$T^iR\cong R$, a square-zero ideal on which the $K$-algebra structure
through $\theta_i$ is the standard one, because $\theta_i$ reduces to the
identity modulo $T$.  Since $X$ is smooth, lifts of $\bar x$ exist locally on
$\Spec R$, and two lifts differ by a unique $K$-derivation of the
structure sheaf of $X$ into $T^iR$ along $x_0$, that is, by an element of
$\Hom(x_0^*\Om,R)=x_0^*T_X(R)$.  A torsor under a vector bundle $V$ is
locally trivial in the Zariski topology, and the functions on it that are
affine-linear along the fibres form an extension
$0\to\cO\to E\to V^\vee\to0$ whose normalized linear forms recover the
torsor; with $V=T_X$ pulled back to $W$ this is~\eqref{eq:ext}.
\end{proof}

If $L/K$ is separable and $P\in X(L)$, the \emph{canonical $i$-jet}
$j_i(P)\in J_iX(L)$ is the composite
$\Spec L[T]/(T^{i+1})\to\Spec L\xrightarrow{P}X$, the first map given by
$\theta_L$ modulo $T^{i+1}$; it is compatible with the $K$-structures since
$\theta_L$ extends $\theta_K$.  If $U\subseteq X$ is an affine chart with
coordinate functions $f_1,\dots,f_n$, the jet scheme $J_iU$ has coordinates
$b_j^{(r)}$ ($0\le j\le i$, $1\le r\le n$), and
\begin{equation}\label{eq:jetcoord}
  b_j^{(r)}\bigl(j_i(P)\bigr)=\partial_t^{(j)}\bigl(f_r(P)\bigr).
\end{equation}
Over a point of $J_{i-1}U$ the fibre of $J_iU$ is cut out by equations that
are affine-linear in the top coordinates $b_i^{(r)}$ (the coefficient of
$T^i$ in $G(\sum_jb_j^{(r)}T^j)=0$ for the equations $G$ of $U$), so the
bundle $E$ of Lemma~\ref{lem:torsor} is generated over the preimage of $U$ by
$1$ and the functions $b_i^{(1)},\dots,b_i^{(n)}$.

\subsection{The tower}
\label{subsec:tower}

Put $W_0=X$.  Suppose $W_{i-1}\subseteq J_{i-1}X$ has been defined, an
integral closed subvariety finite and surjective over $X$, and let
$\cT_i=J_iX\times_{J_{i-1}X}W_{i-1}=\bP(E_i)\setminus D_i$ as in
Lemma~\ref{lem:torsor}.  If $\cT_i$ contains a finite multisection over
$W_{i-1}$ (Lemma~\ref{lem:unique}), let $W_i$ be this multisection;
otherwise the tower stops and $W_i$ is not defined.  By
Lemma~\ref{lem:unique}, each $W_i$ is unique, closed in $J_iX$, finite and
surjective over $X$, and
\[
  K(X)=K(W_0)\subseteq K(W_1)\subseteq\cdots\subseteq K(W_i)
\]
are purely inseparable extensions.  The construction uses no point of $X$.
For each defined $W_i$ let $e_i\ge0$ be the least integer with
$K(W_i)^{p^{e_i}}\subseteq K(X)$; the sequence $(e_i)$ is non-decreasing,
and $e_0=0$.

\begin{lemma}\label{lem:phi}
Let $W_i$ be defined and $e\ge e_i$.  There is a unique morphism of schemes
$\varphi_i^{(e)}\colon X\to W_i$ whose effect on function fields is
$f\mapsto f^{p^e}$; it lies over $F_X^e\colon X\to X$, the projection
$W_i\to W_{i-1}$ carries it to $\varphi_{i-1}^{(e)}$, and
$\varphi_i^{(e+1)}=\varphi_i^{(e)}\circ F_X$.
\end{lemma}

\begin{proof}
On function fields, $f\mapsto f^{p^e}$ maps $K(W_i)$ into $K(X)$ and
restricts to the Frobenius $F^e$ on $K(X)\subseteq K(W_i)$.  Over an affine
open $\Spec S$ of $X$ with preimage $\Spec S_i$ in $W_i$, the ring $S_i$ is
finite over $S$, so each $f\in S_i$ is integral over $S$, $f^{p^e}$ is
integral over $S^{p^e}\subseteq S$, and $f^{p^e}\in S$ because $X$ is
normal.  These maps glue to $\varphi_i^{(e)}$.  Uniqueness holds because $X$
is reduced and $W_i$ is separated; the compatibilities hold on function
fields, hence everywhere.
\end{proof}

\begin{proposition}\label{prop:bfinite}
There are integers $\ell,m,d>0$ such that $\Hom(F_X^{j*}\Om,\Om)\ne0$ implies
$\ell p^j\le dm$.  In particular $b$ is finite.
\end{proposition}

\begin{proof}
Fix $\ell,m$ with~\eqref{eq:gg} globally generated, and $d$ such that
$\Om^\vee\otimes A^d$ is globally generated; dualizing a surjection
$\cO^{\oplus h}\to\Om^\vee\otimes A^d$ gives an embedding of $\Om$ as a
subbundle of $(A^d)^{\oplus h}$.  A nonzero $\phi\colon F_X^{j*}\Om\to\Om$
then gives a nonzero $\psi\colon F_X^{j*}\Om\to A^d$.  The bundle
$\mathrm{Sym}^m(F_X^{j*}\Om)\otimes A^{-\ell p^j}=F_X^{j*}(\mathrm{Sym}^m\Om
\otimes A^{-\ell})$ is globally generated, and $\mathrm{Sym}^m\psi$ maps it
to $A^{dm-\ell p^j}$ by a nonzero map; so $A^{dm-\ell p^j}$ has a nonzero
section, and $dm-\ell p^j\ge0$ since $A$ is ample.
\end{proof}

\subsection{Frobenius exponents}
\label{subsec:exponents}

\begin{proposition}\label{prop:jump}
Suppose $W_i$ is defined and $e=e_i>e_{i-1}$.  Then there is a nonzero
homomorphism $\Phi\colon F_X^{e*}\Om\to\Om^1_{X/k}$ with the following
property: locally on $X$, for every local section $\omega$ of $\Om$,
$\Phi(F_X^{e*}\omega)=dg$ for a local function $g$, where $d$ is the
absolute differential.  Its composite $\phi\colon F_X^{e*}\Om\to\Om$ with
the projection in~\eqref{eq:abs} is nonzero.  Consequently $e_i\le b$ for
every defined $W_i$.
\end{proposition}

\begin{proof}
Write $\psi=\varphi_{i-1}^{(e)}$ and $\psi'=\varphi_{i-1}^{(e-1)}$, which
exists since $e-1\ge e_{i-1}$; then $\psi=\psi'\circ F_X$ by
Lemma~\ref{lem:phi}.  The torsor $\cT_i\to W_{i-1}$ is under
$V=v_{i-1}^*T_X$, where $v_{i-1}\colon W_{i-1}\to X$; its pullback
$\psi^*\cT_i=X\times_{W_{i-1}}\cT_i$ is a torsor under
$\psi^*V=F_X^{e*}T_X$, and $\varphi_i^{(e)}$ gives a section $\sigma$ of it.
Choose an open cover $\{V_\alpha\}$ of $W_{i-1}$, frames
$\varepsilon^\alpha=(\varepsilon^\alpha_1,\varepsilon^\alpha_2)$ of $V$ over
$V_\alpha$ and origins, hence fibre coordinates $y^\alpha$ on
$\cT_i|_{V_\alpha}$ with $y^\beta=G_{\beta\alpha}y^\alpha+H_{\beta\alpha}$ on
overlaps.  The coordinates $u^\alpha=\sigma^*y^\alpha$ of the section are
functions on $X_\alpha=\psi^{-1}(V_\alpha)$ with
\[
  u^\beta=\psi^*(G_{\beta\alpha})\,u^\alpha+\psi^*(H_{\beta\alpha}),\qquad
  \psi^*(G_{\beta\alpha})=\bigl(\psi'^*G_{\beta\alpha}\bigr)^p,\quad
  \psi^*(H_{\beta\alpha})=\bigl(\psi'^*H_{\beta\alpha}\bigr)^p .
\]
Applying $d$ kills the $p$-th powers, so $du^\beta=\psi^*(G_{\beta\alpha})\,
du^\alpha$; as $\psi^*G_{\beta\alpha}$ is the transition matrix of the frames
$\psi^*\varepsilon^\alpha$ of $F_X^{e*}T_X$, the local sections
$\sum_r\psi^*\varepsilon^\alpha_r\otimes du^\alpha_r$ glue to a global
section $\Phi$ of $F_X^{e*}T_X\otimes\Om^1_{X/k}$, that is, a homomorphism
$F_X^{e*}\Om\to\Om^1_{X/k}$.  For a local section $\omega$ of $\Om$ put
$c_r=\langle v_{i-1}^*\omega,\varepsilon^\alpha_r\rangle$; then
$\Phi(F_X^{e*}\omega)=\sum_r(\psi'^*c_r)^p\,du^\alpha_r
=d\bigl(\sum_r(\psi'^*c_r)^pu^\alpha_r\bigr)$.

Suppose $\Phi=0$.  Then $du^\alpha_r=0$, so $u^\alpha_r\in K(X)^p$, and the
$p$-th roots $w^\alpha=(u^\alpha)^{1/p}$ satisfy
$w^\beta=\psi'^*(G_{\beta\alpha})w^\alpha+\psi'^*(H_{\beta\alpha})$, since
Frobenius is injective on $K(X)$.  They define a rational section of
$\psi'^*\cT_i$, hence a rational map $\tau'\colon X\dashrightarrow\cT_i$
over $\psi'$.  Let $\tau=\varphi_i^{(e)}\colon X\to\cT_i$.  On the
coordinate ring of $\cT_i|_{V_\alpha}$, generated over that of $V_\alpha$ by
$y^\alpha$, one has $\tau^*=F\circ\tau'^*$, because $\tau^*=\psi^*=
F\circ\psi'^*$ on functions on $V_\alpha$ and $\tau^*y^\alpha=u^\alpha=
(w^\alpha)^p=F(\tau'^*y^\alpha)$.  Hence $\tau$ and $\tau'$ have the same
kernel, the ideal of $W_i$, and $\tau'^*$ induces a field embedding
$K(W_i)\to K(X)$ that agrees with $\psi'^*$ on $K(W_{i-1})$, hence is
$f\mapsto f^{p^{e-1}}$ on $K(X)$.  For $f\in K(W_i)$ we get
$\tau'^*(f)^{p^e}=\tau'^*(f^{p^e})=f^{p^{2e-1}}$, so $\tau'^*(f)=
f^{p^{e-1}}$ and $f^{p^{e-1}}\in K(X)$, contradicting the minimality of
$e=e_i$.  So $\Phi\ne0$.

If $\phi=0$, then $\Phi$ factors through $\cO_X\,dt\cong\cO_X$, giving a
nonzero map from the ample bundle $F_X^{e*}\Om$ (P1) to $\cO_X$, which is
impossible by (P2).  Hence $\phi\ne0$ and $e\le b$.  Since $e_0=0$ and the
sequence $(e_i)$ only increases at such levels, $e_i\le b$ for all $i$.
\end{proof}

\subsection{Surfaces: the destabilizing line}
\label{subsec:surface}

\begin{proposition}\label{prop:surface}
Let $j\ge1$, $Q=p^j$, and let $\phi\colon F_X^{j*}\Om\to\Om$ be nonzero.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item $\phi$ has rank one.  Let $\cL\subseteq\Om$ be the saturation of its
image, a line bundle, and $\cM=(\Om/\cL)^{\vee\vee}$, so that
$\Om/\cL=I_Z\cM$ with $Z$ finite and $A=\cL+\cM$ in $\mathrm{Pic}(X)$.  Then
$\cL\otimes\cM^{-Q}$ has a nonzero section.
\item $\cM-\rho A$ is nef for every $\rho$ as in Lemma~\ref{lem:tau};
in particular $\cM$ is ample.
\item $(Q+1)\,A\cdot\cM\le v$, $A\cdot\cM\ge\sqrt v$ and $A\cdot\cM\ge c+1$.
Hence
\[
  Q+1\le\sqrt v,\qquad (Q+1)(c+1)\le v,
\]
and $A\cdot\cL>A\cdot\cM$, so $\cL$ destabilizes $\Om$ with respect to $A$.
\item If $\phi$ is the homomorphism of Proposition~\ref{prop:jump} at a
level with $e_i>e_{i-1}$ and $j=e_i$, then the annihilator of $\cL$ in
$T_{X/K}$ is a $p$-closed rational foliation.
\item If on $X_{\Kbar}$ the bundle $\Om$ is generated at the generic point
by global one-forms and Frobenius is injective on $H^1(X_{\Kbar},\cO)$, then
no level of the tower has $e_i>e_{i-1}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) If $\phi$ had rank two, $\det\phi$ would be a nonzero map
$F_X^{j*}A=A^Q\to A$, that is, a nonzero section of $A^{1-Q}$, impossible as
$Q>1$.  A saturated rank-one subsheaf of a rank-two bundle on a smooth
surface is reflexive, hence a line bundle, and the torsion-free quotient is
$I_Z\cM$.  We claim $\phi\circ F_X^{j*}\phi=0$.  Otherwise $\phi$ is nonzero
on the line $F_X^{j*}\cL$ at the generic point, the image of $F_X^{j*}\phi$
there; then by induction the composites
$\phi\circ F_X^{j*}\phi\circ\cdots\circ F_X^{(r-1)j*}\phi\colon
F_X^{rj*}\Om\to\Om$ are nonzero for every $r$, since at each stage the image
at the generic point is the pullback of the line $\cL$, on which $\phi$ is
nonzero.  This contradicts Proposition~\ref{prop:bfinite}.  So $\phi$ vanishes
on $F_X^{j*}\cL$ and factors through $F_X^{j*}(I_Z\cM)$, with image in
$\cL$; off the finite set $Z$ this is a nonzero map $\cM^Q\to\cL$, which
extends over $Z$ because $X$ is normal.

(b) Let $C\subseteq X$ be an integral curve with normalization $\nu$.  The
surjection $\Om\to I_Z\cM$ gives a nonzero quotient line bundle $\cN$ of
$\nu^*\Om$, namely $\nu^*(I_Z\cM)$ modulo torsion, with $\deg\cN\le\cM\cdot
C$.  This quotient is a lift of $\nu$ to $\bP(\Om)$ pulling $\cO(1)$ back to
$\cN$, so global generation of~\eqref{eq:gg} gives $m\deg\cN\ge\ell\,A\cdot
C$.  Hence $(\cM-\rho A)\cdot C\ge0$.  A nef class plus an ample class is
ample.

(c) By (a), $\cL-Q\cM$ is effective, so $A\cdot\cL\ge Q\,A\cdot\cM$ and
$v=A\cdot\cL+A\cdot\cM\ge(Q+1)A\cdot\cM$.  By (b), $\cM^2\ge1$, and the Hodge
index theorem gives $(A\cdot\cM)^2\ge A^2\cM^2\ge v$.  On $\bP(\Om)$ with
$\xi=c_1(\cO(1))$, the composite $\pi^*\cL\to\pi^*\Om\to\cO(1)$ is a nonzero
section of $\cO(1)\otimes\pi^*\cL^{-1}$; its zero divisor $\Delta$ is
effective and nonzero (it contains, over $X\setminus Z$, the section of
quotients killing $\cL$).  As $\xi$ is ample, by (P3)
\[
  0<\xi^2\cdot\Delta=\xi^2(\xi-\pi^*\cL)=A^2-c-A\cdot\cL=A\cdot\cM-c ,
\]
and these are integers.  Combining, $(Q+1)\sqrt v\le v$ and
$(Q+1)(c+1)\le v$.  Finally $A\cdot\cL\ge QA\cdot\cM>A\cdot\cM$.

(d) By the local formula of Proposition~\ref{prop:jump}, at the generic
point the image of $\phi$ is spanned by the relative differentials
$d_{X/K}u_1,d_{X/K}u_2$ of the section coordinates.  As it has rank one,
$\cL_\eta=K(X)\,d_{X/K}u$ for one of them, say $u$, with $d_{X/K}u\ne0$.
The annihilator is the line of $K$-derivations $\partial$ of $K(X)$ with
$\partial(u)=0$; it is closed under brackets, and if $\partial(u)=0$ then
$\partial^p(u)=0$ and $\partial^p$ is again a $K$-derivation.

(e) Suppose $e_i>e_{i-1}$ and let $\phi$ be as in
Proposition~\ref{prop:jump}, base changed to $X_{\Kbar}$.  For a global
one-form $\omega$ on $X_{\Kbar}$, write $\omega=\sum_\kappa a_\kappa\omega_\kappa$
locally with $\omega_\kappa$ local sections of $\Om$; then
$\phi(F^{e*}\omega)=\sum_\kappa a_\kappa^{p^e}\,d_{X/K}g_\kappa
=d\bigl(\sum_\kappa a_\kappa^{p^e}g_\kappa\bigr)$ is a global section of
$B^1=d\cO_{X_{\Kbar}}\subseteq\Om^1_{X_{\Kbar}/\Kbar}$.  Since $\Kbar$ is
perfect, the sequence $0\to\cO\to F_*\cO\xrightarrow{d}F_*B^1\to0$ is exact,
and as $H^0(\cO)\to H^0(F_*\cO)$ is the bijection $x\mapsto x^p$ of $\Kbar$,
$H^0(B^1)\cong\ker\bigl(F\colon H^1(\cO)\to H^1(\cO)\bigr)=0$.  So
$\phi(F^{e*}\omega)=0$ for all global $\omega$; as these $F^{e*}\omega$
generate $F^{e*}\Om$ at the generic point, $\phi=0$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:B}(i)} and \textup{(ii)}]
If $b>0$, apply Proposition~\ref{prop:surface}(c) with $j=b$.  If the tower
has a positive Frobenius level, let $i$ be the first with $e_i>0$; then
$e_i>e_{i-1}=0$, Proposition~\ref{prop:jump} gives a nonzero
$\phi\colon F_X^{e_i*}\Om\to\Om$, and Proposition~\ref{prop:surface}(a),(b)
give $\cL$ and $\cM$ with $j=e_i\ge1$.  The foliation statement is
Proposition~\ref{prop:surface}(d) at this level.
\end{proof}

\section{The jet length}
\label{sec:length}

\subsection{The Taylor deformation and the local ring at Frobenius}
\label{subsec:taylordef}

Let $R=K[[T]]$ and let $\alpha_T\colon K\to R$ be as in
Section~\ref{subsec:jetlength}; it is the composite of $\theta_K$ with the
coefficientwise $q$-power map of $K[[T]]$, hence a ring homomorphism, with
$\alpha_T(t)=t^q+T$, $\alpha_T(c)=c^q$ for $c\in k$, and $\alpha_T\equiv
F_K^b\pmod T$.  Put
\[
  X_R=X\otimes_KR,\qquad X_{\alpha}=X\otimes_{K,\alpha_T}R ,
\]
two smooth projective $R$-schemes with special fibres $X$ and $X^{(q)}$.
The functor of $R$-morphisms $X_R\to X_\alpha$ is represented by an open
subscheme $\cH$ of the Hilbert scheme of $X_R\times_RX_\alpha$ over $R$,
locally of finite type over $R$ \cite[\S5.6]{FGA05}.
The relative Frobenius $F^b_{X/K}\colon X\to X^{(q)}$ is a $K$-point $x_F$ of
the special fibre $\cH_0=\Hom_K(X,X^{(q)})$.

\begin{proposition}\label{prop:localring}
The completed local ring of $\cH$ at $x_F$ is a quotient of $R$:
\[
  \widehat\cO_{\cH,x_F}\cong K[[T]]/(T^N)
\]
for a unique $N\in\mathbb{Z}_{\ge1}\cup\{\infty\}$, where $T^\infty=0$.
\end{proposition}

\begin{proof}
The tangent space of $\cH_0$ at the morphism $F^b_{X/K}$ is
$H^0\bigl(X,(F^b_{X/K})^*T_{X^{(q)}/K}\bigr)=H^0(X,F_X^{b*}T_X)$
\cite[Theorem~I.2.16, (2.16.1)]{Kol96}, \cite[Theorem~5(1)]{AK},
and this vanishes by (P1) and (P2).  So the maximal ideal $\mathfrak m$ of
the local ring at the $K$-rational point $x_F$ satisfies
$\mathfrak m=T\cO+\mathfrak m^2$.  The completion is a complete local
noetherian $R$-algebra with residue field $K=R/(T)$ and zero relative
cotangent space, so $R\to\widehat\cO_{\cH,x_F}$ is surjective by the complete
Nakayama lemma.  The ideals of $K[[T]]$ are $0$ and $(T^N)$, $N\ge0$, and
the quotient is not zero.
\end{proof}

\begin{definition}\label{def:N}
The integer $N=N_{X,t}\in\mathbb{Z}_{\ge1}\cup\{\infty\}$ of
Proposition~\ref{prop:localring} is the \emph{jet length} of $X$ (with
respect to $t$).
\end{definition}

\subsection{Lifts of Frobenius and the tower}
\label{subsec:lifts}

For $i\ge0$ put $R_i=K[T]/(T^{i+1})$.

\begin{lemma}\label{lem:lifts}
$R$-morphisms $\Spec R_i\to\cH$ sending the closed point to $x_F$
correspond bijectively to morphisms of schemes $\psi\colon X\to J_iX$ that
are semilinear over $F_K^b$ \textup{(}the structure map of $J_iX$ composed
with $\psi$ is $X\to\Spec K\xrightarrow{F_K^b}\Spec K$\textup{)} and whose
composite with $J_iX\to X$ is $F_X^b$.
\end{lemma}

\begin{proof}
An $R$-morphism $\Spec R_i\to\cH$ is an $R_i$-morphism $X\otimes_KR_i\to
X\otimes_{K,\alpha_T}R_i$, that is, a morphism of schemes
$\Phi'\colon\Spec\cO_X[T]/(T^{i+1})\to X$ with $\Phi'^*(a)=\alpha_T(a)$
modulo $T^{i+1}$ for $a\in K$.  It sends the closed point to $x_F$ if and
only if its reduction modulo $T$ is $F_X^b$.  On the other hand, let
$X^\natural$ denote the scheme $X$ with the $K$-structure
$X\to\Spec K\xrightarrow{F_K^b}\Spec K$.  By~\eqref{eq:jet}, a morphism
$\psi$ as in the statement is a point of $J_iX$ with values in $X^\natural$,
that is, a morphism $\Spec\cO_X[T]/(T^{i+1})\to X$ under which $a\in K$ pulls
back to $\theta_i$ applied to the structure of $X^\natural$, namely
$\sum_{j\le i}(\partial_t^{(j)}a)^qT^j=\alpha_T(a)$ modulo $T^{i+1}$.  The
two descriptions coincide, and so do the reductions modulo $T$.
\end{proof}

\begin{proposition}\label{prop:tower}
For every $i\ge0$, the level $W_i$ of the tower of
Section~\textup{\ref{subsec:tower}} is defined if and only if $i<N$.  Hence
$N$ is the number of defined levels, and $N=\infty$ if and only if every
$W_i$ is defined.  If $b$ is replaced in the construction of $\alpha_T$ and
$\cH$ by any integer $b'\ge b$, the resulting jet length equals $N$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:localring}, there is an $R$-morphism
$\Spec R_i\to\cH$ centred at $x_F$ if and only if there is a local
$R$-algebra map $K[[T]]/(T^N)\to R_i$, that is, if and only if $i+1\le N$;
and it is then unique.

Suppose $W_i$ is defined.  By Proposition~\ref{prop:jump}, $e_i\le b$, and
$\varphi_i^{(b)}\colon X\to W_i\subseteq J_iX$ of Lemma~\ref{lem:phi} lies
over $F_X^b$ and acts on $K$ as $F_K^b$.  Lemma~\ref{lem:lifts} turns it
into an $R$-morphism $\Spec R_i\to\cH$ centred at $x_F$, so $i<N$.

Conversely we show by induction on $i<N$ that $W_i$ is defined and equals
the image of the unique lift $\psi_i\colon X\to J_iX$ of
Lemma~\ref{lem:lifts}.  For $i=0$, $\psi_0=F_X^b$ and $W_0=X$.  Let
$1\le i<N$.  The lift $\psi_i$ reduces modulo $T^i$ to $\psi_{i-1}$, whose
image is $W_{i-1}$ by induction, so the image $V_i$ of $\psi_i$ lies in
$\cT_i=J_iX\times_{J_{i-1}X}W_{i-1}$.  Since the composite of $\psi_i$ with
the separated morphism $J_iX\to X$ is the finite morphism $F_X^b$, the
morphism $\psi_i$ is proper, so $V_i=\psi_i(X)$ is closed and $X\to V_i$ is
surjective; then $V_i\to X$ is proper, as its composite with a surjection is
proper.  It is also affine, since $J_iX\to X$ is affine.  So $V_i$ is closed, integral, finite and
surjective over $X$, hence finite and dominant over $W_{i-1}$, and it is the
finite multisection of $\cT_i$.  Thus $W_i$ is defined and equals $V_i$.

For $b'\ge b$ the tangent space computation of
Proposition~\ref{prop:localring} is unchanged, $e_i\le b\le b'$, and the
same argument with $\varphi_i^{(b')}$ shows that $W_i$ is defined if and only
if $i$ is less than the jet length defined with $b'$.
\end{proof}

\begin{remark}\label{rem:exit}
For a separable point $P\in X(L)$, $j_0(P)=P\in W_0$.  If $N<\infty$, let
$i(P)\in\{1,\dots,N\}$ be the least $i$ such that $W_i$ is not defined or
$j_i(P)\notin W_i$.  Then $j_{i(P)-1}(P)\in W_{i(P)-1}$ and $j_{i(P)}(P)$ is
a point of the torsor $\cT_{i(P)}$: it lies off the finite multisection
$W_{i(P)}$ if $i(P)<N$, while $\cT_N$ has no finite multisection.  We call
$i(P)$ the \emph{exit level} of $P$.
\end{remark}

\subsection{Frobenius twists}
\label{subsec:twists}

\begin{proposition}[Theorem~\ref{thm:B}(v)]
\label{prop:twist}
Let $X_0$ be a smooth projective geometrically integral surface over $K$
with ample cotangent bundle and $a=p^e$.  Then $b(X_0^{(a)})=b(X_0)$ and
$N_{X_0^{(a)}}=a\,N_{X_0}$.
\end{proposition}

\begin{proof}
Put $Y=X_0^{(a)}=X_0\times_{K,F_K^e}K$ with projection $\mathrm{pr}\colon
Y\to X_0$.  Since $\Om^1_{Y/K}=\mathrm{pr}^*\Om^1_{X_0/K}$ and absolute
Frobenius commutes with every morphism, $F_Y^{j*}\Om^1_{Y/K}=
\mathrm{pr}^*F_{X_0}^{j*}\Om^1_{X_0/K}$, and by flat base change
$\Hom(F_Y^{j*}\Om^1_{Y/K},\Om^1_{Y/K})=\Hom(F_{X_0}^{j*}\Om^1_{X_0/K},
\Om^1_{X_0/K})\otimes_{K,F_K^e}K$.  So $b(Y)=b(X_0)$, and both constructions
use the same $q$.

Let $\gamma\colon K[[S]]\to K[[T]]$ be the ring homomorphism
$\sum_jc_jS^j\mapsto\sum_jc_j^aT^{aj}$; it restricts to $F_K^e$ on $K$.
Writing $\alpha_S$ and $\alpha_T$ for the twisted Taylor homomorphisms with
parameters $S$ and $T$, for $x\in K$
\[
  \alpha_T(x^a)=\alpha_T(x)^a=\sum_j\bigl(\partial_t^{(j)}x\bigr)^{qa}T^{aj}
  =\gamma\bigl(\alpha_S(x)\bigr),
\]
so $\alpha_T\circ F_K^e=\gamma\circ\alpha_S$.  Hence
$Y\otimes_KK[[T]]=(X_0\otimes_KK[[S]])\otimes_{K[[S]],\gamma}K[[T]]$ and
$Y\otimes_{K,\alpha_T}K[[T]]=(X_0\otimes_{K,\alpha_S}K[[S]])
\otimes_{K[[S]],\gamma}K[[T]]$.  The Hom scheme commutes with base change, so
$\cH_Y=\cH_{X_0}\times_{\Spec K[[S]],\gamma}\Spec K[[T]]$, and the relative
Frobenius of $Y$ is the base change of that of $X_0$.  For $n\ge1$, a
$K[[T]]$-morphism $\Spec K[T]/(T^n)\to\cH_Y$ centred at $x_F$ is the same as
a $K[[S]]$-morphism $\Spec K[T]/(T^n)\to\cH_{X_0}$ centred at $x_F$, where
$K[T]/(T^n)$ is a $K[[S]]$-algebra through $\gamma$; by
Proposition~\ref{prop:localring} for $X_0$ such a morphism exists if and only
if $\gamma(S)^{N_{X_0}}=T^{aN_{X_0}}$ vanishes in $K[T]/(T^n)$, that is, if
and only if $n\le aN_{X_0}$.  By Proposition~\ref{prop:localring} for $Y$, it
exists if and only if $n\le N_Y$.  So $N_Y=aN_{X_0}$.
\end{proof}

\section{Heights of jets and the height bound}
\label{sec:heights}

\subsection{Models}
\label{subsec:models}

Fix a projective flat model $\cX\to B$ of $X$, an extension $\cA$ of $A$ to
a line bundle on $\cX$, and a finite cover of $\cX$ by affine open
subschemes $\mathcal U_\alpha$, each lying over an affine open $B_\alpha$ of
$B$, on which $\cA$ is trivial, with generator $\zeta_\alpha$.  Write
$U_\alpha$ for the generic fibre of $\mathcal U_\alpha$, an affine open of
$X$, and $f^\alpha_1,\dots,f^\alpha_{n_\alpha}$ for generators of
$\cO(\mathcal U_\alpha)$ over $\cO(B_\alpha)$; they are coordinate functions
on $U_\alpha$, and $\cO(U_\alpha)=\cO(\mathcal U_\alpha)\otimes_{\cO(B_\alpha)}
K$.  For $P\in X(L)$ and a place $w$ of $L$, the extension
$\widetilde P_L\colon B_L\to\cX$ maps $w$ into some $\mathcal U_\alpha$, and
then $f^\alpha_r(P)\in\cO_w$ for all $r$.  We write $\ord_v(dt)$ for the
order at $v$ of the differential $dt$ with respect to a local generator of
$\omega_B$.

\subsection{The local estimate}
\label{subsec:local}

\begin{lemma}\label{lem:local}
Let $i\ge1$ be such that $W_{i-1}$ is defined.  There are a finite set $S$
of closed points of $B$ and a constant $C\ge0$ with the following property.
Let $L/K$ be finite separable, $P\in X(L)$ with $j_{i-1}(P)\in W_{i-1}$, and
$w$ a place of $L$ over $v$ with $\widetilde P_L(w)\in\mathcal U_\alpha$;
put $c_v=0$ if $v\notin S$ and $c_v=C$ if $v\in S$.  Then for every $r$
\[
  \ord_w\partial_t^{(j)}\bigl(f^\alpha_r(P)\bigr)\ge-c_ve_w\quad(0\le j<i),
  \qquad
  \ord_w\partial_t^{(i)}\bigl(f^\alpha_r(P)\bigr)\ge-i\,\delta_w-c_ve_w .
\]
\end{lemma}

\begin{proof}
\emph{Lower jets.}  On the preimage of $U_\alpha$ in $W_{i-1}$, which is
affine and finite over $U_\alpha$, each jet coordinate $b^{(r)}_j$ with
$j<i$ is a root of a monic polynomial with coefficients in
$\cO(U_\alpha)$.  These finitely many coefficients lie in
$\cO(\mathcal U_\alpha)[1/h]$ for some nonzero $h\in\cO(B_\alpha)$.  Let $S$
contain the zeros of these $h$, the poles of $t$, the zeros and poles of
$dt$, and the complements of the $B_\alpha$.  By~\eqref{eq:jetcoord},
$\partial_t^{(j)}(f^\alpha_r(P))$ is the value of $b^{(r)}_j$ at
$j_{i-1}(P)\in W_{i-1}$, hence a root of a monic polynomial whose
coefficients are values at $P$ of elements of $\cO(\mathcal U_\alpha)[1/h]$.
If $v\notin S$, these coefficients lie in $\cO_w$, and so does the root.  If
$v\in S$, the coefficients have order at least $-C'e_w$ for a constant $C'$,
and so does every root of a monic polynomial with such coefficients.

\emph{Top jet.}  Let $L_w=\kappa(w)((a))$ be the completion, with
uniformizer $a$ and coefficient field $\kappa(w)$; since $\kappa(w)$ is
perfect, the coefficient field is $\bigcap_n\cO_w^{p^n}$, and it contains
$k$.  Let $\theta_a\colon L_w\to L_w[[U]]$, $g\mapsto\sum_m\partial_a^{(m)}
(g)U^m$, be the Taylor homomorphism with respect to $a$ fixing $\kappa(w)$.
The two ring homomorphisms $L\to L_w[[U]]$
\[
  g\longmapsto\theta_a(g),\qquad
  g\longmapsto\theta_L(g)\big|_{T=\theta_a(t)-t}
\]
reduce to the inclusion modulo $U$, are the identity on $k$, and send $t$ to
$\theta_a(t)$; so they agree on $k(t)$, and by Hensel's lemma, as in
Section~\ref{subsec:frob}, on the separable algebraic extension $L$.
Comparing coefficients of $U^i$ for $g=f^\alpha_r(P)$ gives
\begin{equation}\label{eq:composition}
  \partial_a^{(i)}(g)=\partial_t^{(i)}(g)\,\bigl(\partial_a^{(1)}t\bigr)^i
  +\sum_{j<i}\partial_t^{(j)}(g)\,c_{ij},
  \qquad c_{ij}=[U^i]\bigl(\theta_a(t)-t\bigr)^j ,
\end{equation}
where $c_{ij}$ is a polynomial with integer coefficients in
$\partial_a^{(1)}t,\dots,\partial_a^{(i)}t$.  Hasse derivatives with
respect to $a$ preserve $\kappa(w)[[a]]$ and lower the order by at most $m$.
Since $g\in\cO_w$, $\partial_a^{(i)}(g)\in\cO_w$.  If $v\notin S$, then
$t\in\cO_w$ and the $c_{ij}$ are integral; if $v\in S$, their orders are at
least $-C''e_w$.  The lower jets are bounded as just shown.  Finally
$\partial_a^{(1)}t=dt/da$ has order $e_w\ord_v(dt)+\delta_w$
by~\eqref{eq:RH}, and $\ord_v(dt)=0$ for $v\notin S$.  Solving
\eqref{eq:composition} for $\partial_t^{(i)}(g)$ gives the bound, after
enlarging $C$.
\end{proof}

The point of Lemma~\ref{lem:local} is the coefficient $i$ of the
different: it holds because the lower jets are confined to the fixed finite
multisection $W_{i-1}$, so that only the leading term of
\eqref{eq:composition} can carry a pole at a good place.

\subsection{The height of a jet}
\label{subsec:jetheight}

\begin{lemma}\label{lem:jetheight}
Let $i\ge1$ be such that $W_{i-1}$ is defined, and let
$\cT_i=\bP(E_i)\setminus D_i$ be the torsor over $W_{i-1}$.  Then
\[
  h_{D_i}\bigl(j_i(P)\bigr)\le i\,\dsep(P)+O(1)
\]
for every separable $P\in X(\Kbar)$ with $j_{i-1}(P)\in W_{i-1}$.
\end{lemma}

\begin{proof}
Let $L=K(P)$ and $y=j_i(P)\in\cT_i(L)$, a normalized linear form $\lambda_y$
on the fibre of $E_i$ at $j_{i-1}(P)$.  Choose $l$ such that
$E_i\otimes v_{i-1}^*A^l$ is globally generated on $W_{i-1}$, by sections
$\sigma_1,\dots,\sigma_M$; then the $\sigma_m$ generate
$\cO_{\bP(E_i)}(1)\otimes\pi^*v_{i-1}^*A^l=\cO(D_i+lH)$.  We apply
Lemma~\ref{lem:localheight} with $\cN=\widetilde P_L^{\,*}\cA^l$, whose
generic fibre $P^*A^l$ is identified with the fibre of $\cO(D_i+lH)$ at $y$
through $\lambda_y$; so $\sigma_m(y)=\lambda_y(\sigma_m)$.

Let $w$ be a place of $L$ with $\widetilde P_L(w)\in\mathcal U_\alpha$.  By
the description of $E_i$ in Section~\ref{subsec:jetschemes}, on the
preimage of $U_\alpha$ in $W_{i-1}$ we have
$\sigma_m=(c_{m0}+\sum_rc_{mr}b^{(r)}_i)\,\zeta_\alpha^{\,l}$, with $c_{mr}$
regular functions on that affine preimage, hence polynomials in the lower
jet coordinates $b^{(r)}_j$ ($j<i$) with coefficients in $\cO(U_\alpha)$.
Enlarging $S$ and $C$ to absorb the denominators of these finitely many
coefficients, Lemma~\ref{lem:local} gives $\ord_w c_{mr}(j_{i-1}(P))\ge
-c_ve_w$, and therefore
\[
  -\ord_w\Bigl(\frac{\lambda_y(\sigma_m)}{\zeta_\alpha(P)^l}\Bigr)
  =-\ord_w\Bigl(c_{m0}+\sum_rc_{mr}\,\partial_t^{(i)}(f^\alpha_r(P))\Bigr)
  \le i\,\delta_w+2c_ve_w ,
\]
using $\lambda_y(1)=1$ and~\eqref{eq:jetcoord}.  Since $\zeta_\alpha(P)^l$
generates $\cN$ at $w$, this bounds $\varepsilon_w(y)$.  Summing over $w$,
with $\sum_w\delta_w\deg w=\deg\Diff(L/K)$ and $\sum_{w\mid v}e_w\deg w=[L:K]
\deg v$, Lemma~\ref{lem:localheight} gives
\[
  h_{D_i+lH}(y)\le\frac{\deg\widetilde P_L^{\,*}\cA^l}{[L:K]}
  +i\,\dsep(P)+O(1)=l\,h_A(P)+i\,\dsep(P)+O(1).
\]
Since $h_H(y)=h_A(P)+O(1)$ by (H2), the lemma follows.
\end{proof}

\subsection{Points with inseparable residue field}
\label{subsec:insep}

\begin{lemma}\label{lem:insep}
Let $\rho=\ell/m$ be as in Lemma~\ref{lem:tau}.  For every $P\in X(\Kbar)$
with $s(P)>1$,
\[
  \rho\,h_A(P)\le\dabs(P)+O(1)=s(P)^{-1}\dsep(P)+O(1).
\]
\end{lemma}

\begin{proof}
Let $L=K(P)$ and let $M$ be the maximal separable subextension.  By
Lemma~\ref{lem:dabs}, $L=M^{1/s}$ with $s\ge p$, so $K\subseteq M\subseteq
L^p$ and $dt=0$ in the one-dimensional $L$-vector space $\Om^1_{L/k}$.  The
pullback of differentials along $P\colon\Spec L\to X$ is a map
$P^*\Om^1_{X/k}\to\Om^1_{L/k}$ killing $dt$, hence by~\eqref{eq:abs} a map
$P^*\Om\to\Om^1_{L/k}$.  It is nonzero: otherwise the coordinates $f(P)$ of
$P$ in a chart would satisfy $d(f(P))=0$, so $f(P)\in L^p$, and
$L=K(f(P))\subseteq L^p$, which is impossible since $[L:L^p]=p$.  So it is a
rank-one quotient of $P^*\Om$, that is, a point $P'\in\bP(\Om)(L)$ over $P$
with $P'^*\cO(1)\cong\Om^1_{L/k}$, the generic fibre of $\omega_{B_L}$.

We apply Lemma~\ref{lem:localheight} on $\bP(\Om)$ to the
bundle~\eqref{eq:gg}, which is generated by sections $\sigma$ coming from
the space $H^0(X,\mathrm{Sym}^m\Om\otimes A^{-\ell})$, with the line bundle
$\cN=\omega_{B_L}^{\otimes m}\otimes\widetilde P_L^{\,*}\cA^{-\ell}$.  On
$U_\alpha$ such a section is
$\sum g\,df^\alpha_{r_1}\cdots df^\alpha_{r_m}\otimes\zeta_\alpha^{-\ell}$
with $g\in\cO(U_\alpha)$, so its value at $P'$ is
\[
  \sum g(P)\,d\bigl(f^\alpha_{r_1}(P)\bigr)\cdots d\bigl(f^\alpha_{r_m}(P)\bigr)
  \otimes\zeta_\alpha(P)^{-\ell}.
\]
At a place $w$ with $\widetilde P_L(w)\in
\mathcal U_\alpha$ the differentials $d(f^\alpha_r(P))$ are regular, since
$f^\alpha_r(P)\in\cO_w$, and $g(P)$ is integral up to the fixed
denominators of $g$; so $\varepsilon_w(P')\le c_ve_w$ with $c_v=0$ outside
a finite set.  By (H3), $h(P')\ge-O(1)$ for the globally generated
bundle~\eqref{eq:gg}, and Lemma~\ref{lem:localheight} gives
\[
  -O(1)\le\frac{m\deg\omega_{B_L}-\ell\deg\widetilde P_L^{\,*}\cA}{[L:K]}
  +O(1)=m\,\dabs(P)-\ell\,h_A(P)+O(1).
\]
Divide by $m$ and use $\dabs(P)=(2g_B-2+\dsep(P))/s$ with
$|2g_B-2|/s$ bounded.
\end{proof}

\subsection{The height bound}
\label{subsec:A1}

\begin{theorem}\label{thm:A1bound}
Suppose $N<\infty$, and let $\rho<\tau$ and $0<\theta<\rho/3$ be rational.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item For $1\le i<N$ and every separable $P\in X(\Kbar)$ with exit level
$i(P)=i$ \textup{(}Remark~\textup{\ref{rem:exit})},
$\rho\,h_A(P)\le i\,\dsep(P)+O(1)$.
\item There is a proper closed subset $Z\subsetneq X$ such that
$\theta\,h_A(P)\le N\,\dsep(P)+O(1)$ for every separable $P\in X(\Kbar)
\setminus Z$ with exit level $N$.
\item For every $P\in X(\Kbar)$ with $s(P)>1$,
$\rho\,h_A(P)\le s(P)^{-1}\dsep(P)+O(1)$.
\end{enumerate}
In particular the bound~\eqref{eq:mainbound} of alternative~\textup{(A1)}
holds, and on the separable branch the coefficient $3N$ may be replaced by
$i$ for points with exit level $i<N$.
\end{theorem}

\begin{proof}
(a) The point $y=j_i(P)$ lies in $\cT_i$ off the finite multisection $W_i$.
Lemma~\ref{lem:nonterminal}, with $W=W_{i-1}$ and $W'=W_i$, gives
$h_{D_i}(y)\ge\rho\,h_A(P)-O(1)$, and Lemma~\ref{lem:jetheight} gives
$h_{D_i}(y)\le i\,\dsep(P)+O(1)$.  (b) The torsor $\cT_N$ over $W_{N-1}$ has
no finite multisection, and Lemma~\ref{lem:terminal} applies with
$W=W_{N-1}$; combine with Lemma~\ref{lem:jetheight} for $i=N$.
(c) is Lemma~\ref{lem:insep}.

Given $\epsilon>0$, choose $\rho<\tau$ with $1/\rho\le(1+\epsilon)/\tau$ and
$\theta<\rho/3$ with $1/\theta\le3(1+\epsilon)/\tau$, and let
$Z_\epsilon=Z$ be the set of (b).  There are finitely many levels, so the
bounded terms can be taken uniform.  For separable $P\notin Z_\epsilon$:
if $i(P)<N$, then $h_A(P)\le\rho^{-1}i(P)\dsep(P)+O(1)$, which is at most
$(1+\epsilon)\tau^{-1}i(P)\dsep(P)+O(1)\le(1+\epsilon)\tau^{-1}\,3N\dsep(P)
+O(1)$; if $i(P)=N$, then $h_A(P)\le\theta^{-1}N\dsep(P)+O(1)\le
(1+\epsilon)\tau^{-1}\,3N\dsep(P)+O(1)$.  For $s(P)>1$, (c) gives
$h_A(P)\le(1+\epsilon)\tau^{-1}s(P)^{-1}\dsep(P)+O(1)$.
\end{proof}

The exceptional set $Z_\epsilon$ is built from fixed linear systems on the
compactified torsor $\bP(E_N)$ and their zero divisors
(Lemma~\ref{lem:terminal}); it is not chosen in terms of rational points.

\section{Infinite jet length}
\label{sec:infinite}

In this section $N=\infty$.  We use the notation of
Section~\ref{subsec:taylordef}, and write $\eta$ for the generic point of
$\Spec R$, so that $R_\eta=K((T))$.

\subsection{The formal motion}
\label{subsec:motion}

\begin{proposition}\label{prop:motion}
There is an $R$-morphism $\Phi\colon X_R\to X_\alpha$ whose special fibre is
$F^b_{X/K}$.  It is finite, flat and surjective of degree $q^2$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:localring}, $R\to\widehat\cO_{\cH,x_F}$ is an
isomorphism, so $\cO_{\cH,x_F}\to\widehat\cO_{\cH,x_F}\cong R$ is an
$R$-algebra retraction; it defines an $R$-point of $\cH$ through $x_F$, that
is, an $R$-morphism $\Phi$ with special fibre $F^b_{X/K}$.  The set of points
of $X_R$ isolated in their fibre under $\Phi$ is open \cite[13.1.4]{EGA4}
and contains the special fibre, on which $\Phi$ is finite.  Its complement is
closed, so its image in $\Spec R$ is closed and misses the closed point, hence
is empty.  Thus $\Phi$ is quasi-finite and proper, hence finite.  The schemes
$X_R$ and $X_\alpha$ are integral and regular of dimension three.  The image
of $\Phi$ is closed and, $\Phi$ being finite, of dimension three, so $\Phi$
is surjective.  Hence $\Phi$ is finite and surjective between integral
schemes, with $X_\alpha$ normal; by incomparability and going down
\cite[Tag~00H8]{Stacks}, $\dim\cO_{X_R,x}=\dim\cO_{X_\alpha,\Phi(x)}$ for
every $x\in X_R$, so $\Phi$ is flat by miracle flatness
\cite[Tag~00R4]{Stacks},
and its degree is constant on the connected scheme $X_\alpha$, equal to the
degree $q^2$ of $F^b_{X/K}$.
\end{proof}

\subsection{The reverse motion}
\label{subsec:reverse}

\begin{proposition}\label{prop:reverse}
There is an $R$-morphism $\Psi\colon X_\alpha\to X^{(q^2)}\otimes_KR$,
finite, flat and surjective of degree $q^2$, with
\[
  \Psi\circ\Phi=F^{2b}_{X/K}\otimes_KR .
\]
Consequently the generic fibres $\Phi_\eta$ and $\Psi_\eta$ are finite,
surjective and radicial, of degree $q^2$.
\end{proposition}

\begin{proof}
Let $U$ be a second variable and $\Phi_U\colon X\otimes_KK[[U]]\to
X\otimes_{K,\alpha_U}K[[U]]$ the morphism of Proposition~\ref{prop:motion}
with parameter $U$.  Let $\beta\colon K[[U]]\to K[[T]]$ be the continuous
ring homomorphism with $\beta|_K=\alpha_T$ and $\beta(U)=-T^q$.  The two ring
homomorphisms $\beta\circ\alpha_U$ and $a\mapsto a^{q^2}$ from $K$ to
$K[[T]]$ agree on $k$ (both give $c^{q^2}$) and on $t$, since
\[
  \beta(\alpha_U(t))=\beta(t^q+U)=(t^q+T)^q-T^q=t^{q^2},
\]
and both reduce to $a\mapsto a^{q^2}$ modulo $T$; by Hensel's lemma, as in
Section~\ref{subsec:frob}, they agree on $K$.  Base changing $\Phi_U$ along
$\beta$ therefore gives an $R$-morphism
$\Psi\colon X\otimes_{K,\alpha_T}R=X_\alpha\to X\otimes_{K,F_K^{2b}}R=
X^{(q^2)}\otimes_KR$, finite, flat and surjective of degree $q^2$, whose
special fibre is the base change of $F^b_{X/K}$ along $F_K^b$, namely
$F^b_{X^{(q)}/K}$.  So $\Psi\circ\Phi$ is an $R$-point of the $K$-scheme
$\mathcal K=\Hom_K(X,X^{(q^2)})$ whose closed point is
$F^{2b}_{X/K}=F^b_{X^{(q)}/K}\circ F^b_{X/K}$.  The tangent space of
$\mathcal K$ there is $H^0(X,F_X^{2b*}T_X)=0$
\cite[Theorem~I.2.16, (2.16.1)]{Kol96}, \cite[Theorem~5(1)]{AK}, by (P1)
and (P2), so the
local ring of $\mathcal K$ at this $K$-point is the field $K$.  As $\Spec R$
is local, the $K$-morphism $\Spec R\to\mathcal K$ factors through
$\Spec\cO_{\mathcal K,F^{2b}}=\Spec K$, which gives the displayed identity.
On generic fibres, $\Psi_\eta\circ\Phi_\eta$ is a relative Frobenius,
hence universally injective; so $\Phi_\eta$ is radicial.  As $\Phi_\eta$ is
finite flat of positive degree, hence surjective, every pair of geometric
points identified by $\Psi_\eta$ lifts to a pair identified by
$\Psi_\eta\circ\Phi_\eta$, so $\Psi_\eta$ is radicial too.
\end{proof}

\subsection{The constant correspondence}
\label{subsec:constant}

\begin{proposition}[alternative (A2)]
\label{prop:A2}
If $N=\infty$, the conclusions of alternative~\textup{(A2)} of
Theorem~\textup{\ref{thm:A}} hold.
\end{proposition}

\begin{proof}
Let $\iota_1,\iota_2\colon K\to K((T))$ be the inclusion and $\alpha_T$.
They agree with $c\mapsto c$ and $c\mapsto c^q$ on $k$, and $\iota_1(k)=
\iota_2(k)=k$ since $k$ is perfect.  The field $\iota_2(K)$ is the function
field of the curve $B_2$ obtained from $B$ by twisting its $k$-structure by
$F_k^b$, and $\iota_2(t)=t^q+T$ is transcendental over $\iota_1(K)=K$.  As
$B$ is geometrically integral, the compositum
$\mathbb F=\iota_1(K)\iota_2(K)\subset K((T))$ is the function field of the
surface $B\times_kB_2$.

Choose a projective flat model $\cX\to B$ of $X$ and a dense affine open
$U_1\subseteq B$ over which $\cX$ is smooth \cite[Tag~0C0C]{Stacks}, has
geometrically integral fibres \cite[Tags~0578 and~0559]{Stacks},
\cite[12.2.4]{EGA4}, and has fibres with ample cotangent bundle: $\cO(1)$ on
$\bP(\Om^1_{\cX_{U_1}/U_1})$ is ample on the generic fibre, hence relatively
ample over a neighbourhood of the generic point \cite[Tag~0D2N]{Stacks}, and
so ample on every fibre over it; we shrink $U_1$ into that neighbourhood.  Let
$B_2$, $U_2$ be $B$, $U_1$ with the twisted
$k$-structure above, and let $V\subseteq U_1\times_kU_2$ be a nonempty affine
open.  Then $\Spec K((T))=\varprojlim\Spec A$, where $A$ runs through the
finitely generated $\cO(V)$-subalgebras of $K((T))$.  Put $S=\Spec A$,
$\cX_1=\cX\times_{B,\mathrm{pr}_1}S$ and
$\cX_2=\cX\times_{B_2,\mathrm{pr}_2}S$; these are smooth projective over $S$
with geometrically integral fibres, and their fibres over $\Spec K((T))$ are
the generic fibres of $X_R$ and $X_\alpha$.  Hence, for $A$ large enough,
$\Phi_\eta$ and $\Psi_\eta$ are induced by $S$-morphisms
\[
  \Phi_S\colon\cX_1\to\cX_2,\qquad\Psi_S\colon\cX_2\to\cX_1^{(q^2)}
\]
with $\Psi_S\circ\Phi_S=F^{2b}_{\cX_1/S}$, twist and relative Frobenius taken
over $S$ \cite[Tag~01ZM]{Stacks}, and $\Phi_S,\Psi_S$ are finite locally free
of degree $q^2$ \cite[Tag~06AC]{Stacks}; see also \cite[8.8.2, 8.10.5
and~11.2.6]{EGA4} for the descent of the morphisms and of the identity, and of
finiteness and flatness.  The morphism $S\to B\times_kB_2$ is
dominant since $\cO(V)\to A$ is injective.  Put
\[
  \mathcal D_S=\Psi_S^*\,\omega_{\cX_1^{(q^2)}/S}\otimes\omega_{\cX_2/S}^{\otimes-q},
\]
whose fibre over $\Spec K((T))$ is
$\mathcal D_\eta$, where
$\mathcal D=\Psi^*K_{X^{(q^2)}\otimes R/R}\otimes K_{X_\alpha/R}^{\otimes-q}$
on $X_\alpha$.
On the special fibre of $\Spec R$, $\Psi$ is $F^b_{X^{(q)}/K}$, and
$(F^b_{X^{(q)}/K})^*K_{X^{(q^2)}}=K_{X^{(q)}}^{\otimes q}$, so $\mathcal D$ is
trivial there.  The numbers $\mathcal D^2$ and $\mathcal D\cdot
K_{X_\alpha/R}$ on the fibres are locally constant in flat projective
families, being determined by Euler characteristics, so they vanish on the
generic fibre, and hence on every fibre of $\cX_2\to S$.

The image of $S$ contains a dense open subset $\Omega$ of $B\times_kB_2$
\cite[Tag~054K]{Stacks}.  Choose a closed point $b_0\in U_1$ such that $\Omega$
meets $\{b_0\}\times B_2$.  As $b_0\in U_1$, the fibre $Y=\cX_{b_0}$ is a smooth
projective geometrically integral surface over the finite extension
$\kappa(b_0)$ of $k$ with ample cotangent bundle.  Then $S_{b_0}=S\times_B
\{b_0\}$ maps dominantly to $B_2\otimes_k\kappa(b_0)$; choose a closed point
$s$ of its generic fibre, so that $\kappa(s)$ is a finite extension of
$\kappa(b_0)\cdot\iota_2(K)$, hence, through $\iota_2$, of $K$.  At $s$:
the fibre of $\cX_1$ is $Y\otimes_{\kappa(b_0)}\kappa(s)$, a constant surface,
since $\kappa(b_0)$ is finite over the subfield $k$ of $\kappa(s)$; the fibre
of $\cX_2$ is $X\otimes_K\kappa(s)$; and the fibre of $\cX_1^{(q^2)}$ is
$Y^{(q^2)}\otimes\kappa(s)$.  Let $f$ and $g$ be the fibres of $\Phi_S$ and
$\Psi_S$ at $s$.  Then $g\circ f$ is the relative $q^2$-power Frobenius of
$Y$, and both are finite flat of degree $q^2$, hence surjective.  So $f$ is
radicial because $g\circ f$ is, and $g$ is radicial because, $f$ being
surjective, every pair of geometric points identified by $g$ lifts to a pair
identified by $g\circ f$.  Base change to $\Kbar$ gives the morphisms of~(A2).

The divisor $\mathcal D_s=g^*K_{Y^{(q^2)}}-qK_X$ on $X_{\kappa(s)}$ satisfies
$\mathcal D_s^2=\mathcal D_s\cdot K_X=0$.  As $K_X$ is ample, the Hodge index
theorem gives $\mathcal D_s\equiv0$.

Finally, let $K_1=\kappa(b_0)K$, a finite separable extension of $K$, and
$\mathcal G=\Hom_{K_1}(X_{K_1},Y^{(q^2)}_{K_1})$.  The morphism $g$ is a
$\kappa(s)$-point of $\mathcal G$, lying over a point $z$ with
$\kappa(z)\subseteq\kappa(s)$, and $g$ is defined over $\kappa(z)$.  The
tangent space of $\mathcal G$ at $g$ is $H^0(g^*T_{Y^{(q^2)}})=0$
\cite[Theorem~I.2.16, (2.16.1)]{Kol96}, \cite[Theorem~5(1)]{AK}, because
$g^*\Om^1_{Y^{(q^2)}}$ is ample by (P1); so $\mathcal G$ is unramified over
$K_1$ at $z$ and $\kappa(z)/K_1$ is finite separable \cite[Tag~02G8]{Stacks}.
The same argument with $\Hom(Y_{K_1},X_{K_1})$ and $H^0(f^*T_X)=0$ applies
to $f$, and the compositum of the two fields is a finite separable extension
of $K$ over which $f$ and $g$ are defined.
\end{proof}

\begin{remark}\label{rem:b0}
If $b=0$ and $N=\infty$, then $q=1$, so $f$ and $g$ are finite flat of
degree one, hence isomorphisms, and $X$ is isotrivial.
\end{remark}

\section{Constant domination, Frobenius descent, and Theorem~\ref{thm:B}}
\label{sec:domination}

\subsection{Constant domination forces infinite jet length}
\label{subsec:domination}

\begin{proposition}\label{prop:dominated}
If $X_{\Kbar}$ admits a dominant rational map from a constant variety, then
$N=\infty$.
\end{proposition}

\begin{proof}
There are a finite extension $L/K$, a finite extension $k'\subseteq L$ of $k$,
a normal projective geometrically integral variety $Y_0$ over $k'$ and a
dominant rational map $u\colon Y_L=Y_0\otimes_{k'}L\dashrightarrow X_L$:
descend the source and the map to a finite level, and replace the source by
the normalization of a projective model of a component.  Since $k'$ is
perfect, $Y_L$ is normal and integral.

\emph{The separable case.}  Suppose $L/K$ is separable.  Let $V\subseteq Y_L$
be the domain of definition of $u$; its complement has codimension at least
two, since $Y_L$ is normal and $X$ is proper.  Because $\theta_L$ is the
identity on $k'$ (Section~\ref{subsec:frob}), $\mathrm{id}\otimes\theta_L$ is
a ring homomorphism $\cO_{Y_0}\otimes_{k'}L\to(\cO_{Y_0}\otimes_{k'}L)[[T]]$;
modulo $T^{i+1}$ it gives a morphism $V[T]/(T^{i+1})\to V$ compatible with
the $K$-structures through $\theta_i$, and composing with $u$ gives, by
\eqref{eq:jet}, a morphism $j_i(u)\colon V\to J_iX$ of $K$-schemes lifting
$u$, compatible with reduction.

We show by induction that $W_i$ is defined and $j_i(u)(V)\subseteq W_i$.
For $i=0$ this is clear.  Let $i\ge1$; by induction $j_i(u)$ maps $V$ into
$\cT_i=\bP(E_i)\setminus D_i$.  Let $m$ be as in Lemma~\ref{lem:compact} and
$\sigma\in H^0(\bP(E_i),mD_i-H)$.  On $\cT_i$ the section $1^{\otimes m}$
generates $\cO(mD_i)$, so $\sigma/1^{\otimes m}$ is a section of
$\cO(-H)$ there, and $j_i(u)^*(\sigma/1^{\otimes m})\in H^0(V,u^*A^{-1})$.
This group is zero.  Indeed, let $\varsigma$ be a nonzero element; the image
of $u$ contains a dense open subset of $X_L$, so for large $n$ there is
$z\in H^0(X_L,A^n)$ that vanishes at a point of $u(V)$ but not identically on
$u(V)$.  Then $\varsigma^n\cdot u^*z$ is a nonzero element of
$H^0(V,\cO)=H^0(Y_L,\cO)$, a field since $Y_L$ is normal, projective and
integral; so it vanishes nowhere, whereas $u^*z$ vanishes at a point of $V$.
Hence every $\sigma$ vanishes on $j_i(u)(V)$, and the closure $Z'$ of
$j_i(u)(V)$ in $\cT_i$ is contained in $\Bs(mD_i-H)$, which is disjoint from
$D_i$ and finite over $W_{i-1}$ (Lemma~\ref{lem:compact}).  $Z'$ is integral,
finite over $W_{i-1}$, and dominates $X$, so it has dimension two and maps
onto $W_{i-1}$.  It is therefore the finite multisection of $\cT_i$: $W_i$ is
defined and equals $Z'$.

\emph{The general case.}  Let $M$ be the maximal separable subextension of
$L/K$ and $a'=[L:M]=p^{e'}$.  By Lemma~\ref{lem:dabs}, $x\mapsto x^{a'}$ is an
isomorphism $\varphi\colon L\to M$; it restricts to $F_{k'}^{e'}$ on $k'$ and
to $F_K^{e'}$ on $K$.  Transport of structure along $\varphi$ turns $u$ into a
dominant rational map
$Y_0^{(a')}\otimes_{k'}M\dashrightarrow X\otimes_{K,F_K^{e'}}M=
X^{(a')}\otimes_KM$ from a constant variety, with $M/K$ separable.  By the
separable case, $N_{X^{(a')}}=\infty$, and by Proposition~\ref{prop:twist},
$a'N_X=\infty$.
\end{proof}

\begin{corollary}\label{cor:equiv}
$N=\infty$ if and only if $X_{\Kbar}$ admits a dominant rational map from a
constant variety.
\end{corollary}

\begin{proof}
If $N=\infty$, the morphism $f$ of Proposition~\ref{prop:A2} is finite and
surjective from the constant surface $Y_{\Kbar}$.  The converse is
Proposition~\ref{prop:dominated}.
\end{proof}

\subsection{Frobenius descent}
\label{subsec:descent}

\begin{lemma}\label{lem:splitting}
Let $Z$ be a smooth projective $K$-scheme and $e\ge0$.  Sections over $Z$ of
the pullback along $F_Z^e$ of the torsor $J_1Z\to Z$ correspond bijectively to
splittings of $F_Z^{e*}$ of the sequence~\eqref{eq:abs} for $Z$, that is, to
homomorphisms $r\colon F_Z^{e*}\Om^1_{Z/k}\to\cO_Z$ with $r(F_Z^{e*}dt)=1$.
\end{lemma}

\begin{proof}
A section is a morphism $Z\to J_1Z$ over $F_Z^e$; by~\eqref{eq:jet}, as in
Lemma~\ref{lem:lifts}, it is a ring homomorphism $\cO_Z\to\cO_Z[\varepsilon]$
($\varepsilon^2=0$) of the form $f\mapsto f^{p^e}+D(f)\varepsilon$, with
$D(a)=(\partial_t^{(1)}a)^{p^e}$ for $a\in K$.  Such a $D$ is exactly a
$k$-derivation of $\cO_Z$ into the $\cO_Z$-module $F^e_{Z*}\cO_Z$ with
$D(t)=1$; by the universal property of $\Om^1_{Z/k}$ and adjunction it is the
same as $r$, via $D(f)=r(F_Z^{e*}df)$.
\end{proof}

\begin{proposition}\label{prop:descent}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item The sequence~\eqref{eq:abs} for $X$ splits if and only if $X\cong
Z^{(p)}$ for a smooth projective surface $Z$ over $K$.  The splitting is
then unique, and $Z$ is determined by $X$ up to isomorphism.
\item If $X$ is not isotrivial, there are a unique $e\ge0$ and a surface
$X_0$, unique up to isomorphism, with $X\cong X_0^{(p^e)}$ and
\eqref{eq:KS} non-split for $X_0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Two splittings differ by an element of $\Hom(\Om,\cO_X)=H^0(T_X)=0$.  A
splitting is a $k$-derivation $V$ of $\cO_X$ with $V(t)=1$
(Lemma~\ref{lem:splitting} with $e=0$).  On $K$, $V$ is $d/dt$, and $V^p$ is
a derivation vanishing on $k(t)$, hence on the separable extension $K$; so
$V^p$ is $K$-linear, a global vector field, and $V^p=0$.  On a $V$-stable
affine open $\Spec S$, put $E(g)=\sum_{m=0}^{p-1}\frac{(-t)^m}{m!}V^m(g)$; a
direct computation gives $V\circ E=\frac{(-t)^{p-1}}{(p-1)!}V^p=0$ and
$g=\sum_{n=0}^{p-1}\frac{t^n}{n!}E(V^ng)$, and applying $V^{p-1}$ to a
relation $\sum_nt^ng_n=0$ with $g_n\in S^V$ shows that the sum is direct.
Hence $S=\bigoplus_{n<p}t^nS^V=S^V\otimes_{K^p}K$, and $S^V$ contains $S^p$
and is a finitely generated $K^p$-algebra by the Artin--Tate lemma, since
$S$ is finite over $S^V$ and finitely generated over $K^p$.  These rings glue to a scheme $Z'$
over $K^p$ with the same underlying space as $X$ and $X\cong
Z'\otimes_{K^p}K$; $Z'$ is smooth and projective by faithfully flat
descent.  Transporting $Z'$ along the isomorphism $K^p\to K$, $x\mapsto
x^{1/p}$, gives $Z$ with $Z^{(p)}\cong X$.  Conversely, on $Z^{(p)}=Z
\otimes_{K,F_K}K$ the derivation $1\otimes d/dt$ is a splitting; by
uniqueness it is the splitting of $X$, and its invariants recover $Z$.

(b) Put $X_{(0)}=X$ and, as long as~\eqref{eq:abs} splits for $X_{(n)}$, let
$X_{(n+1)}$ be the surface $Z$ of (a) for $X_{(n)}$; each $X_{(n)}$ has ample
cotangent bundle, since ampleness can be checked after a field extension.
Suppose this never stops.  Then $X\cong X'_n\otimes_{K^{p^n}}K$ for a
$K^{p^n}$-form $X'_n$, for every $n$.  Fix $m$ with $mK_X$ very ample and the
corresponding embedding $X\subseteq\bP^M_K$.  Let $\mathrm{Hilb}$ be the
Hilbert scheme of subschemes of $\bP^M$ with the Hilbert polynomial of $X$
\cite[Tag~0CZY]{Stacks}, a projective scheme over $\mathbb F_p$
\cite[Ch.~5]{FGA05}, and let $O$ be the
scheme-theoretic image of the orbit map
$\mathrm{PGL}_{M+1,K}\to\mathrm{Hilb}_K$, $\sigma\mapsto\sigma[X]$; it does
not depend on the basis.
Since the pluricanonical embedding commutes with field extension, and
scheme-theoretic images of quasi-compact morphisms commute with flat base
change \cite[Tag~081I]{Stacks}, $O$ is defined over $K^{p^n}$ for every $n$,
hence over
$\bigcap_nK^{p^n}$: a subspace of $K^r$ has a unique basis in reduced row
echelon form, so if it is spanned by vectors with coordinates in $K^{p^n}$
for every $n$, the entries of that basis lie in $\bigcap_nK^{p^n}$; apply
this to the graded pieces of the saturated homogeneous ideal of $O$ in a fixed
projective embedding over $\mathbb F_p$ of $\mathrm{Hilb}$.
A nonconstant element of $K$ has a zero or a pole of some nonzero order,
which cannot be divisible by every $p^n$, and $k$ is algebraically closed in
$K$; so $\bigcap_nK^{p^n}=k$ and $O=O_0\otimes_kK$.  The orbit of
$[X_{\Kbar}]$ is dense in $O_{\Kbar}$ and, by Chevalley's theorem
\cite[Tag~054K]{Stacks}, contains a nonempty open subset of $O_{\Kbar}$; being
the union of the translates of that subset, it is open.  Moreover the
$\kbar$-points of
$O_0\otimes_k\kbar$ are dense in $O_{\Kbar}$; so the orbit contains a
$\kbar$-point $[Y]$, and $X_{\Kbar}\cong Y\otimes_{\kbar}\Kbar$, contrary to
the hypothesis.  So the process stops at some $e$, and $X_0=X_{(e)}$ has a
non-split sequence~\eqref{eq:KS}.  If $X\cong Z^{(p^{e'})}$ with
\eqref{eq:KS} non-split for $Z$, then by (a) and induction $Z\cong X_{(e')}$,
so the process stops at $e'$, and $e'=e$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:B}}
\label{subsec:proofB}

Parts (i) and (ii) were proved in Section~\ref{subsec:surface}, and part (v)
is Proposition~\ref{prop:twist}.

\begin{proof}[Proof of Theorem~\textup{\ref{thm:B}(iii)} and \textup{(iv)}]
Let $X$ be non-isotrivial and $X\cong X_0^{(a)}$, $a=p^e$, as in
Proposition~\ref{prop:descent}(b).  By Proposition~\ref{prop:twist},
$b(X_0)=b(X)$ and $N_X=aN_{X_0}$.  We show that under each of (1)--(5) the
level $W_1$ of the tower of $X_0$ is not defined, so $N_{X_0}=1$ by
Proposition~\ref{prop:tower}; then $N_X=a<\infty$, which is (iv), and
alternative~(A1) holds, which is (iii).

Suppose $W_1$ is defined for $X_0$, with Frobenius exponent $e_1$.  By
Lemma~\ref{lem:phi}, $\varphi_1^{(e_1)}\colon X_0\to W_1\subseteq J_1X_0$
lies over $F_{X_0}^{e_1}$, so it is a section of the pullback of $J_1X_0$
along $F_{X_0}^{e_1}$, and by Lemma~\ref{lem:splitting} it splits
$F_{X_0}^{e_1*}$ of~\eqref{eq:KS}.  This contradicts~(4) directly, and it
contradicts the choice of $X_0$ if $e_1=0$.  So under (1), (2), (3) or (5)
we may assume $e_1>0=e_0$.  Under~(5): the conditions on $X_{\Kbar}$ hold on
$(X_0)_{\Kbar}$, which is the conjugate of $X_{\Kbar}$ by the automorphism
$x\mapsto x^{1/a}$ of $\Kbar$, and Proposition~\ref{prop:surface}(e) for
$X_0$ excludes $e_1>e_0$.  Under (1)--(3): Proposition~\ref{prop:jump} gives a
nonzero $F_{X_0}^{e_1*}\Om\to\Om$, so $b(X)=b(X_0)\ge1$ and there is a nonzero
$\phi\colon F_X^{b*}\Om\to\Om$ with $q=p^b\ge p$.
Proposition~\ref{prop:surface}(c) for $X$ shows that $\Om$ is not
semistable, contradicting (1); that $p+1\le q+1\le\sqrt v$, contradicting
(2); and that $(q+1)(c+1)\le v$.  Under (3), $v>0$ forces $c+1>0$, so
$(p+1)(c+1)\le(q+1)(c+1)\le v$, a contradiction.  Finally, if $v\le3c$ then
$c>0$ and $v\le3c<3(c+1)\le(p+1)(c+1)$, so (3) holds.
\end{proof}

\section{Non-density}
\label{sec:nondensity}

\subsection{Points of bounded height}
\label{subsec:bounded}

\begin{lemma}\label{lem:param}
Let $\kappa$ be a perfect field, $C$ a smooth projective geometrically
integral curve over $\kappa$, $F=\kappa(C)$, $V\subseteq\bP^n_F$ a projective
variety, and $c_0\ge0$.  If the points $P\in V(F)$ of naive height at most
$c_0$ are Zariski dense in $V$, then $V$ admits a dominant rational map from
a constant variety $S\otimes_\kappa F$.
\end{lemma}

\begin{proof}
Let $P=(x_0:\cdots:x_n)\in V(F)$ have height $h(P)\le c_0$, where
$h(P)=\deg\Delta$ for $\Delta=\sum_v\max_j(-\ord_vx_j)\,v$.  Fix a
$\kappa$-rational effective divisor $\Delta_0$ on $C$ of degree at least
$c_0+g_C$.  By Riemann--Roch, $H^0(C,\cO(\Delta_0-\Delta))$ contains some
$\phi\ne0$, and then $\phi x_j\in\Gamma=H^0(C,\cO(\Delta_0))$ for all $j$.  Let
$\gamma_1,\dots,\gamma_r$ be a $\kappa$-basis of $\Gamma\subseteq F$, and write
$y_j=\sum_\kappa s_{j\kappa}\gamma_\kappa$ for a point
$s=(s_{j\kappa})$ of $\bP^{r(n+1)-1}_\kappa$.  For each of finitely many
homogeneous equations $G$ of $V$, $G(y_0,\dots,y_n)$ is a polynomial in the
$s_{j\kappa}$ with coefficients in a finite-dimensional $\kappa$-subspace of
$F$; expanding in a basis of that subspace, $G(y)=0$ becomes finitely many
homogeneous equations over $\kappa$.  They define a closed subscheme
$S\subseteq\bP^{r(n+1)-1}_\kappa$, and the linear projection
$s\mapsto(y_0:\cdots:y_n)$ is a rational map $\mathrm{ev}\colon S_F
\dashrightarrow V$, defined at every point of $S(\kappa)$ because the
$\gamma_\kappa$ are linearly independent over $\kappa$.  Every point of height
at most $c_0$ is $\mathrm{ev}(s)$ for some $s\in S(\kappa)$.  If these points
are dense, then for some irreducible component $S_1$ of $S$ the image of
$(S_1)_F$ is dense.  As $F/\kappa$ is a regular extension, $(S_1)_F$ is
irreducible, and $(S_{1,\mathrm{red}})\otimes_\kappa F$ is a constant variety
dominating $V$.
\end{proof}

\subsection{Non-density in alternative (A1)}
\label{subsec:A1nondense}

\begin{proposition}\label{prop:A1nondense}
If $N<\infty$, then $X(K')$ is not Zariski dense in $X_{K'}$ for every
finite extension $K'$ of $K$, $K'=K$ included.
\end{proposition}

\begin{proof}
Let $Z_1$ be the exceptional set of Theorem~\ref{thm:A1bound} for
$\epsilon=1$.  For $P\in X(K')$, $K(P)\subseteq K'$, so $\dsep(P)\le
\dsep(K')$ and $s(P)\le[K':K]$ by Lemma~\ref{lem:dabs}, and the
bound~\eqref{eq:mainbound} gives $h_A(P)\le c_0$ for $P\in X(K')\setminus
Z_1$, with $c_0$ depending on $K'$.  Suppose $X(K')$ is dense in $X_{K'}$.
Then so is
$X(K')\setminus Z_1$, whose points have bounded height in the embedding by a
multiple of $A$.  Lemma~\ref{lem:param} for $\kappa$ the algebraic closure of
$k$ in $K'$ and $F=K'$ gives a dominant rational map to $X_{K'}$ from a
constant variety, so $N=\infty$ by Proposition~\ref{prop:dominated}, a
contradiction.
\end{proof}

With Theorem~\ref{thm:A1bound}, Proposition~\ref{prop:A2} and
Corollary~\ref{cor:equiv}, this completes the proof of
Theorem~\ref{thm:A}.

\subsection{Finite constant fields}
\label{subsec:finite}

\begin{lemma}\label{lem:constmaps}
Let $k_1$ be a finite field, $C_1$ a smooth projective geometrically
integral curve over $k_1$, and $Y_1$ a smooth projective surface over $k_1$
with ample cotangent bundle.  Then the images of all $k_1$-morphisms
$C_1\to Y_1$ are contained in a finite union of curves and points of $Y_1$.
\end{lemma}

\begin{proof}
A constant morphism has image a $k_1$-rational point, and there are finitely
many.  Let $h\colon C_1\to Y_1$ be nonconstant, with image an integral curve
$\Gamma$ and normalization $\nu\colon\widetilde\Gamma\to\Gamma$.  The
morphism $\widetilde\Gamma\to Y_1$ is birational onto $\Gamma$, so its
differential $\nu^*\Om^1_{Y_1}\to\omega_{\widetilde\Gamma}$ is nonzero, and its
image is a quotient line bundle $\cN$ of $\nu^*\Om^1_{Y_1}$ with
$\deg\cN\le\deg\omega_{\widetilde\Gamma}$.  Fix $\ell',m'$ with
$\cO_{\bP(\Om^1_{Y_1})}(m')\otimes\pi^*K_{Y_1}^{-\ell'}$ globally generated
(Lemma~\ref{lem:tau} for $Y_1$); as in Proposition~\ref{prop:surface}(b),
$m'\deg\cN\ge\ell'K_{Y_1}\cdot\Gamma$.  In particular
$\deg\omega_{\widetilde\Gamma}>0$.  The morphism $C_1\to\widetilde\Gamma$
induced by $h$ factors as a purely inseparable morphism, which preserves the
degree of the canonical bundle (as in Lemma~\ref{lem:dabs}), followed by a
separable morphism of some degree $\delta\ge1$, for which Riemann--Hurwitz
gives $\deg\omega_{C_1}\ge\delta\deg\omega_{\widetilde\Gamma}$.  Hence
\[
  K_{Y_1}\cdot\Gamma\le\frac{m'}{\ell'}\,\deg\omega_{C_1}.
\]
Since $K_{Y_1}$ is ample, fix $m$ with $mK_{Y_1}$ very ample and the
corresponding embedding $Y_1\subseteq\bP^M_{k_1}$, so that
$\deg\Gamma=m\,K_{Y_1}\cdot\Gamma$.  Let $|k_1|=p^{r_1}$.  The purely
inseparable factor $C_1\to C'$ of $C_1\to\widetilde\Gamma$ has some degree
$p^e$; as in Lemma~\ref{lem:dabs}, $k_1(C')=k_1(C_1)^{p^e}$, so $C'\cong
C_1^{(p^e)}$ over $k_1$, and since $F^{r_1}$ is the identity of $k_1$, $C'$ is
$k_1$-isomorphic to one of the $r_1$ curves $C_1^{(p^{e_0})}$, $0\le
e_0<r_1$.  The separable factor $C'\to\widetilde\Gamma$ has degree
$\delta\le\deg\omega_{C_1}/\deg\omega_{\widetilde\Gamma}\le\deg\omega_{C_1}$,
because $\deg\omega_{\widetilde\Gamma}$ is a positive integer.  Hence the
composite $C'\to\Gamma\subseteq\bP^M$ is a $k_1$-morphism of degree
$\delta\deg\Gamma\le D_0:=m\,\frac{m'}{\ell'}(\deg\omega_{C_1})^2$, and its
image is $\Gamma$.  By the construction in the proof of
Lemma~\ref{lem:param} (with $\kappa=k_1$ and $F=k_1(C')$), every such
morphism is $\mathrm{ev}(s)$ for a $k_1$-point $s$ of a projective space over
$k_1$ that depends only on $C'$ and $D_0$; as $k_1$ is finite, there are only
finitely many.  So the image
curves $\Gamma$ belong to a finite set, which depends only on $C_1$, $Y_1$ and
the embedding.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:C}}]
Let $k$ be finite.  If $N<\infty$, Proposition~\ref{prop:A1nondense}
applies.  If $N=\infty$, Proposition~\ref{prop:A2} gives a finite extension
$K'$ of $K$, a smooth projective surface $Y_*=Y^{(q^2)}$ with ample cotangent
bundle over a finite field $k_1\subseteq K'$, which we may take to be the
algebraic closure of $k$ in $K'$, and a finite surjective morphism
$g\colon X_{K'}\to Y_*\otimes_{k_1}K'$.  Let $B'=B_{K'}$, a smooth projective
geometrically integral curve over $k_1$ with function field $K'$.  A point
$P\in X(K)$ gives $g(P)\in Y_*(K')$, that is, a morphism $h_P\colon B'\to
Y_*$, and $g(P)$ lies over the image of the generic point of $B'$.  By
Lemma~\ref{lem:constmaps} all $h_P(B')$ lie in a finite union $\Sigma$ of
curves and points of $Y_*$, so $X(K)\subseteq g^{-1}(\Sigma\otimes_{k_1}K')$,
a closed subset of $X_{K'}$ of dimension at most one.  Its image in $X$ under
the finite projection $X_{K'}\to X$ is a proper closed subset containing
$X(K)$.
\end{proof}

\begin{remark}\label{rem:gentype}
In Theorem~\ref{thm:C} the ampleness of the cotangent bundle cannot be
replaced by the hypothesis that $X$ is of general type.  Let $r\ge4$ be a
power of $p$, and let $S\subset\bP^3_{\mathbb F_p}$ be the surface $G=0$, where
$G=x^ry-xy^r-z^rw+zw^r$.  Since $r=0$ in $\mathbb F_p$, the partial
derivatives of $G$ are $-y^r$, $x^r$, $w^r$ and $-z^r$, which have no common
zero in $\bP^3$; so $S$ is smooth.  As a hypersurface in $\bP^3$ it satisfies
$H^0(S,\cO_S)=\mathbb F_p$, so it is geometrically connected, hence, being
smooth, geometrically integral, and by adjunction $K_S=\cO_S(r+1-4)=\cO_S(r-3)$, which
is ample because $r\ge4$.  So $S$ is of general type.  On the open subset
$U_S\subset\mathbb A^2_{\mathbb F_p}$ where $\mu^{r^2}\ne\mu$, with
coordinates $\mu,s$, put
\[
  x=\mu^r,\qquad y=\frac{s-s^r}{\mu^{r^2}-\mu},\qquad z=1,\qquad w=s+\mu y .
\]
Then $x^ry-xy^r=\mu^{r^2}y-\mu^ry^r$ and $z^rw-zw^r=w-w^r=s-s^r+\mu
y-\mu^ry^r$, and these agree because $(\mu^{r^2}-\mu)y=s-s^r$.  So the
formulas define a morphism $\psi\colon U_S\to S$.  It is injective on
geometric points: $x$ determines $\mu$, as Frobenius is injective, and then
$s=w-\mu y$.  Hence the image of $\psi$ has dimension two, and $\psi$ is
dominant because $S$ is irreducible.  Now let $K$ be as in
Section~\ref{subsec:setting}, for instance with $k$ finite.  As $K$ is
infinite, $U_S(K)$ is Zariski dense in $(U_S)_K$; if a closed subset of $S_K$
contains $\psi(U_S(K))$, its preimage under $\psi_K$ is all of $(U_S)_K$, so
it contains the dense image of $\psi_K$ and equals $S_K$.  Thus the smooth
projective geometrically integral surface $S_K$ of general type has Zariski
dense $K$-points.
\end{remark}

\section{The one-grade flag bound}
\label{sec:flag}

In this section $X$ is any smooth projective geometrically integral surface
over $K$, and $u,v$ are as in Section~\ref{subsec:results}.  Since $t$ is a
$p$-basis of $K$ over $k$, $K(X)/K(u,v)$ is separable algebraic and
$K(u,v)/K$ is purely transcendental, $\{t,u,v\}$ is a $p$-basis of $K(X)$
over $k$, and $du,dv,dt$ is a basis of $\Om^1_{K(X)/k}$.  Let
$E=\Om^1_{X/k}$, a vector bundle of rank three by~\eqref{eq:abs}.

\subsection{Construction}
\label{subsec:flagconstr}

Let $U\subseteq X$ be a nonempty open set on which $u,v$ are regular and
$du,dv,dt$ is a frame of $E$.  Over $U$,
$F_1=\langle du\rangle\subset F_2=\langle du,dv\rangle\subset E$ is a flag of
subbundles, that is, a section $U\to\mathrm{Fl}(E)$ of the full flag bundle
of $E$, which is projective over $X$.  Let $\widetilde X$ be the
normalization of the closure of its image and $\pi\colon\widetilde X\to X$ the
projection, a projective birational morphism which is an isomorphism over
$U$.  The universal flag pulls back to a flag of subbundles $F_1\subset
F_2\subset\pi^*E$ with locally free quotients, and we put
\[
  \cL_1=F_1,\qquad\cL_2=F_2/F_1,\qquad\cL_3=\pi^*E/F_2 .
\]
By~\eqref{eq:abs}, $\det E\cong\cO_X\,dt\otimes K_X\cong K_X$, using the
trivialization of the line $\cO_X\,dt$ by $dt$; hence
$\cL_1\otimes\cL_2\otimes\cL_3\cong\det\pi^*E\cong\pi^*K_X$.

\subsection{Proof of Theorem~\ref{thm:D}}
\label{subsec:proofD}

Let $P\in U(\Kbar)$, $L=K(P)$, and $\widetilde P=\pi^{-1}(P)$.  Pulling back
differentials along $P\colon\Spec L\to X$ gives a map
$\mu\colon P^*E\to\Om^1_{L/k}$, which is surjective, because $\Om^1_{L/k}$ is
generated by $dt$ and the differentials of the coordinates of $P$; so
$\mu\ne0$, and $\Om^1_{L/k}$ is one-dimensional.  The images of $du,dv,dt$
are $d(u(P)),d(v(P)),dt$, and $d(g)=0$ in $\Om^1_{L/k}$ if and only if
$g\in L^p$.  Hence, with $j=j(P)$ as in~\eqref{eq:jP} and $F_0=0$, $F_3=
\pi^*E$: $\mu$ vanishes on $F_{j-1}$ at $\widetilde P$ and not on $F_j$.  It
induces a nonzero map
\[
  \bar\mu\colon\widetilde P^*\cL_j\longrightarrow\Om^1_{L/k}.
\]
(In the case $j=3$, $u(P),v(P)\in L^p$, so $\mu\ne0$ forces $t\notin L^p$.)

\emph{The bound (a).}  Fix a projective flat model $\widetilde\cX\to B$ of
$\widetilde X$ with an extension $\widetilde\cL_j$ of $\cL_j$ to a line
bundle, and a finite cover of $\widetilde\cX$ by affine open subschemes
$\mathcal V_\beta$, each over an affine open of $B$, on which
$\widetilde\cL_j$ is trivial with generator $\lambda_\beta$, and whose
generic fibres $V_\beta$ map into affine charts $U'_\beta$ of $X$ with
coordinate functions $\varphi_{\beta1},\dots,\varphi_{\beta n}$.  On the
affine scheme $V_\beta$, lift $\lambda_\beta$ to a section $\hat\lambda_\beta$
of $F_j$ and write it as a section of $\pi^*E$:
\[
  \hat\lambda_\beta=g_{\beta0}\,dt+\sum_rg_{\beta r}\,\pi^*d\varphi_{\beta r},
  \qquad g_{\beta r}\in\cO(V_\beta).
\]
The finitely many functions $g_{\beta r}$ and $\varphi_{\beta r}$ have
fixed denominators on the models.  Let $w$ be a place of $L$ over $v$ with
$\widetilde P_L(w)\in\mathcal V_\beta$.  Then $\lambda_\beta(\widetilde P)$
generates $\widetilde P_L^{\,*}\widetilde\cL_j$ at $w$, and
\[
  \bar\mu\bigl(\lambda_\beta(\widetilde P)\bigr)=g_{\beta0}(\widetilde P)\,dt
  +\sum_rg_{\beta r}(\widetilde P)\,d\bigl(\varphi_{\beta r}(P)\bigr).
\]
Outside a finite set $S$ of places $v$, determined by the denominators and
by the zeros and poles of $t$ and $dt$, every term is a regular differential
at $w$; at $v\in S$ its poles are bounded by $c\,e_w$ for a constant $c$
(the differential of a function of order at least $-n$ has order at least
$-n-1$, and $\ord_w(dt)=e_w\ord_v(dt)+\delta_w$ when $L/K$ is separable,
while $dt=0$ in $\Om^1_{L/k}$ otherwise).  So $\bar\mu$ is a nonzero
homomorphism of line bundles
$\widetilde P_L^{\,*}\widetilde\cL_j\to\omega_{B_L}(\sum_{w\mid S}c\,e_w\,w)$,
and
\[
  \deg\widetilde P_L^{\,*}\widetilde\cL_j\le\deg\omega_{B_L}
  +c\,[L:K]\sum_{v\in S}\deg v .
\]
Dividing by $[L:K]$ gives $h_{\cL_j}(\widetilde P)\le\dabs(P)+O(1)$.  The flag
itself is not extended over the model: only the line bundles
$\cL_j$ are, and the vertical contributions are absorbed into the bounded
term through the fixed constants $c$ and the finite set $S$.

\emph{The additive form (b).}  By (H2) and the isomorphism
$\cL_1\otimes\cL_2\otimes\cL_3\cong\pi^*K_X$,
\[
  h_{K_X}(P)=h_{\pi^*K_X}(\widetilde P)+O(1)
  =h_{\cL_{j(P)}}(\widetilde P)+I_{u,v}(P)+O(1),
\]
and (a) gives (b).  The replacement of $\dabs(P)$ by $s(P)^{-1}\dsep(P)$ is
Lemma~\ref{lem:dabs}.\qed

\subsection{The size of the defect}
\label{subsec:pencil}

\begin{remark}\label{rem:pencil}
Let $G$ be a line bundle on $X$ and $s_0,s_1\in H^0(X,G)$ linearly
independent, and suppose $u=s_1/s_0$, completed by some $v$ to a separating
transcendence basis.  The local expressions $s_0\,ds_1-s_1\,ds_0$ define a
nonzero global section $\omega$ of $\Om^1_{X/k}\otimes G^{\otimes2}$, equal to
$s_0^2\,du$ where $s_0\ne0$.  As $F_1$ is saturated in $\pi^*E$ and contains
$du$ at the generic point, $\pi^*\omega$ is a nonzero section of
$F_1\otimes\pi^*G^{\otimes2}$.  Hence
\[
  \cL_1\cong\pi^*G^{\otimes-2}\bigl(\widetilde Z\bigr)
\]
for an effective divisor $\widetilde Z$ on $\widetilde X$, and for every
$P\in U(\Kbar)$ with $j(P)=1$,
\[
  I_{u,v}(P)=h_{K_X}(P)+2\,h_G(P)-h_{\widetilde Z}(\widetilde P)+O(1),
\]
while part~(a) of Theorem~\ref{thm:D} on this class reads
$h_{\widetilde Z}(\widetilde P)\le2\,h_G(P)+\dabs(P)+O(1)$.  Thus on the
class $j(P)=1$ the defect exceeds $h_{K_X}(P)$ as soon as
$h_{\widetilde Z}(\widetilde P)<2h_G(P)-O(1)$, and part~(a) is there a
proximity statement for the effective divisor $\widetilde Z$, not a bound on
$h_{K_X}$.  For $G=K_X^{\otimes n}$ the term $2h_G(P)$ is $2n\,h_{K_X}(P)+O(1)$.
\end{remark}

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, manuscript
organization, citation checking and language editing.  The author reviewed
and approved the final manuscript and accepts full responsibility for its
contents.


\begin{thebibliography}{99}

\bibitem{AV92}
D.~Abramovich and J.~F.~Voloch,
\newblock Toward a proof of the Mordell--Lang conjecture in characteristic~\textit{p},
\newblock \emph{Internat. Math. Res. Notices} \textbf{1992}, no.~5, 103--115.

\bibitem{AV96}
D.~Abramovich and J.~F.~Voloch,
\newblock Lang's conjectures, fibered powers, and uniformity,
\newblock \emph{New York J. Math.} \textbf{2} (1996), 20--34.

\bibitem{AK}
C.~Araujo and J.~Koll\'ar,
\newblock Rational curves on varieties,
\newblock in \emph{Higher Dimensional Varieties and Rational Points
(Budapest, 2001)}, Bolyai Soc. Math. Stud.~12, Springer, Berlin, 2003,
13--68; \texttt{arXiv:math/0203173} \textup{(}theorem numbers as in the
arXiv version\textup{)}.

\bibitem{BG06}
E.~Bombieri and W.~Gubler,
\newblock \emph{Heights in Diophantine Geometry},
\newblock New Mathematical Monographs~4, Cambridge University Press,
Cambridge, 2006.

\bibitem{BLR90}
S.~Bosch, W.~L\"utkebohmert and M.~Raynaud,
\newblock \emph{N\'eron Models},
\newblock Ergebnisse der Mathematik und ihrer Grenzgebiete~(3)~21,
Springer, Berlin, 1990.

\bibitem{Bui92}
A.~Buium,
\newblock Intersections in jet spaces and a conjecture of S.~Lang,
\newblock \emph{Ann. of Math. (2)} \textbf{136} (1992), 557--567.

\bibitem{BV96}
A.~Buium and J.~F.~Voloch,
\newblock Lang's conjecture in characteristic~\textit{p}: an explicit bound,
\newblock \emph{Compositio Math.} \textbf{103} (1996), 1--6.

\bibitem{Eas08}
R.~W.~Easton,
\newblock Surfaces violating Bogomolov--Miyaoka--Yau in positive
characteristic,
\newblock \emph{Proc. Amer. Math. Soc.} \textbf{136} (2008), 2271--2278;
\texttt{arXiv:math/0511455}.

\bibitem{FGA05}
B.~Fantechi, L.~G\"ottsche, L.~Illusie, S.~L.~Kleiman, N.~Nitsure and
A.~Vistoli,
\newblock \emph{Fundamental Algebraic Geometry: Grothendieck's FGA
Explained},
\newblock Mathematical Surveys and Monographs~123, American Mathematical
Society, Providence, RI, 2005.

\bibitem{Gas16}
C.~Gasbarri,
\newblock On some differences between number fields and function fields,
\newblock \emph{Riv. Mat. Univ. Parma (N.S.)} \textbf{7} (2016), 1--18;
\texttt{arXiv:1606.06517} \textup{(}numbering as in the arXiv version\textup{)}.

\bibitem{GR18}
H.~Gillet and D.~R\"ossler,
\newblock Rational points of varieties with ample cotangent bundle over
function fields,
\newblock \emph{Math. Ann.} \textbf{371} (2018), 1137--1162;
\texttt{arXiv:1312.6008}.

\bibitem{EGA4}
A.~Grothendieck and J.~Dieudonn\'e,
\newblock \'El\'ements de g\'eom\'etrie alg\'ebrique~IV,
\newblock \emph{Publ. Math. IH\'ES} \textbf{20} (1964), \textbf{24} (1965),
\textbf{28} (1966), \textbf{32} (1967).

\bibitem{Hru96}
E.~Hrushovski,
\newblock The Mordell--Lang conjecture for function fields,
\newblock \emph{J. Amer. Math. Soc.} \textbf{9} (1996), 667--690.

\bibitem{Kim97}
M.~Kim,
\newblock Geometric height inequalities and the Kodaira--Spencer map,
\newblock \emph{Compositio Math.} \textbf{105} (1997), 43--54.

\bibitem{KTV00}
M.~Kim, D.~S.~Thakur and J.~F.~Voloch,
\newblock Diophantine approximation and deformation,
\newblock \emph{Bull. Soc. Math. France} \textbf{128} (2000), 585--598;
\texttt{arXiv:math/9906218}.

\bibitem{Kle66}
S.~L.~Kleiman,
\newblock Toward a numerical theory of ampleness,
\newblock \emph{Ann. of Math. (2)} \textbf{84} (1966), 293--344.

\bibitem{Kol96}
J.~Koll\'ar,
\newblock \emph{Rational Curves on Algebraic Varieties},
\newblock Ergebnisse der Mathematik und ihrer Grenzgebiete~(3)~32,
Springer, Berlin, 1996.

\bibitem{Lan83}
S.~Lang,
\newblock \emph{Fundamentals of Diophantine Geometry},
\newblock Springer, New York, 1983.

\bibitem{Laz04}
R.~Lazarsfeld,
\newblock \emph{Positivity in Algebraic Geometry I, II},
\newblock Ergebnisse der Mathematik und ihrer Grenzgebiete~(3)~48, 49,
Springer, Berlin, 2004.

\bibitem{MD84}
M.~Martin-Deschamps,
\newblock Propri\'et\'es de descente des vari\'et\'es \`a fibr\'e cotangent
ample,
\newblock \emph{Ann. Inst. Fourier (Grenoble)} \textbf{34} (1984), no.~3,
39--64.

\bibitem{Mor95}
A.~Moriwaki,
\newblock Geometric height inequality on varieties with ample cotangent
bundles,
\newblock \emph{J. Algebraic Geom.} \textbf{4} (1995), 385--396;
\texttt{arXiv:alg-geom/9311003}.

\bibitem{Nog81}
J.~Noguchi,
\newblock A higher-dimensional analogue of Mordell's conjecture over
function fields,
\newblock \emph{Math. Ann.} \textbf{258} (1981/82), 207--212.

\bibitem{Ros11}
D.~R\"ossler,
\newblock On the Manin--Mumford and Mordell--Lang conjectures in positive
characteristic,
\newblock \emph{Algebra Number Theory} \textbf{7} (2013), 2039--2057;
\texttt{arXiv:1104.4311}.

\bibitem{Ros14}
D.~R\"ossler,
\newblock Strongly semistable sheaves and the Mordell--Lang conjecture over
function fields,
\newblock \emph{Math. Z.} \textbf{294} (2020), 1035--1049;
\texttt{arXiv:1412.7303}.

\bibitem{Sam66}
P.~Samuel,
\newblock Compl\'ements \`a un article de Hans Grauert sur la conjecture de
Mordell,
\newblock \emph{Publ. Math. IH\'ES} \textbf{29} (1966), 55--62.

\bibitem{Ser79}
J.-P.~Serre,
\newblock \emph{Local Fields},
\newblock Graduate Texts in Mathematics~67, Springer, New York, 1979.

\bibitem{SK79}
T.~Shioda and T.~Katsura,
\newblock On Fermat varieties,
\newblock \emph{T\^ohoku Math. J. (2)} \textbf{31} (1979), 97--115.

\bibitem{Stacks}
The Stacks project authors,
\newblock \emph{The Stacks project},
\newblock \texttt{https://stacks.math.columbia.edu}, 2026.

\bibitem{Vol97}
J.~F.~Voloch,
\newblock Diophantine geometry in characteristic~\textit{p}: a survey,
\newblock in \emph{Arithmetic Geometry (Cortona, 1994)}, Sympos. Math.~37,
Cambridge Univ. Press, Cambridge, 1997, 260--278.

\end{thebibliography}
\end{document}